\documentclass[11pt]{article}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{booktabs}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}

\title{Coherent information of platypus channels:\\ exact additivity and the one-qutrit-environment bound}
\author{John Tripodo}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For any finite product of the original platypus channels, we prove that
the maximum one-shot coherent information is the sum of the one-use
maxima, even when the parameters differ. This determines the quantum
capacity of each channel in the original family without assuming spin
alignment.

We then tensor one copy of the qutrit-environment channel \(M_4\)
with any finite product from the original family. A product input still attains the sum of the one-use maxima.
Optimizing over all complex joint inputs can raise that value by at most
a universal defect, strictly below \(0.002\) bits (Lean-verified), independent of the
number and biases of the remaining factors. Gibbs duality makes the
sector optimization explicit. An adaptive qubit measurement then
equalizes two conditional qutrit quantities, leaving a single
integrable error in the interpolation. With two qubit-environment
factors the product baseline is optimal among real inputs. Complex inputs
with no weight in the fully active sector cannot exceed it either. General exact additivity and the quantum
capacity of \(M_4\) remain open.
\end{abstract}

\section{Introduction}

We use natural logarithms for entropy and one-shot coherent information.
The quantum capacity \(Q(\cN)\), measured in qubits per use, is the regularized
coherent information converted to base two~\cite{Lloyd97,Shor02,Devetak05}:
\[
 Q(\cN)=\lim_{n\to\infty}\frac{Q^{(1)}(\cN^{\otimes n})}{n\log 2},\qquad
 Q^{(1)}(\cN)=\max_\rho\, I_c(\rho,\cN),\quad
 I_c(\rho,\cN)=S(\cN(\rho))-S(\cN^c(\rho)),
\]
where \(\cN^c\) is a complementary channel. Because \(Q^{(1)}\) can be strictly
superadditive, \(Q\) is known in closed form only for special classes such as
degradable channels~\cite{DevetakShor05}. The \emph{platypus channels}
\(\cN_s\), \(0\le s\le 1\), introduced by Leditzky, Leung, Siddhu, Smith and
Smolin~\cite{LLSSS23,LLSSS23b}, are simple qutrit-input channels that are neither
degradable nor antidegradable. They display striking superadditivity when combined
with other channels. Leditzky, Leung, Siddhu, Smith and Smolin computed the one-use value,
reduced the many-use optimization to erasure sectors, and proved additivity
conditional on spin alignment~\cite[Sections IV--VI]{LLSSS23}. The strengthened
majorization formulation of Alhejji and Knill~\cite{AK24} holds at the two-letter level by Alhejji's result~\cite[Section 4.3]{Alhejji25}, but Song and Chen gave a three-qubit
counterexample at Ky Fan rank three~\cite{SongChen26}. This does not refute
the original entropy formulation.
Smith and Wu's unconditional additivity result for their two-parameter
family applies on the boundary \(s=0\) or \(s+t=1\); on the original
platypus line \(t=0\) it therefore gives the endpoints, and they leave
weak additivity in its interior open~\cite[Proposition V.5 and Section V-C.2]{SmithWu25}.

The exact additivity and capacity results in Part~I concern the original
one-parameter family. Neither part proves strong additivity with arbitrary
assisting channels. Both theoretical assisted superadditivity~\cite{LLSSS23b} and
the photonic demonstration using a symmetric platypus and a qubit amplitude-damping
assistant~\cite{GuoEtAl26} fall outside its hypotheses.

The author's separate manuscript~\cite{TripodoSym} treats the fixed
symmetric channel. Here the biases can vary independently from site to site.
The central additional step is a biased one-site entropy bound, applied with
a distinct tangent and coefficient at each site under a common interpolation
parameter. The symmetric numerical value below recovers the earlier result.
The separate Lean proof for the symmetric channel did not cover this
extension. The companion artifact for the present work formalizes the
heterogeneous result directly.

We address the original family as follows. Write \(h(x)=-x\log
x-(1-x)\log(1-x)\) (natural logarithms throughout) and, for \(1/2\le p\le 1\),
\[
 C(p)=\max_{1/2\le x\le 1}\bigl\{x+e^{h(p)}\,x^p(1-x)^{1-p}\bigr\}.
\]

We take \(0\log 0=0\) and \(0^0=1\) in this formula, so the objective
is \(2x\) at \(p=1\).

\begin{theorem}\label{thm:main}
For \(p_1,\dots,p_n\in[1/2,1]\) let \(\cN_{p_i}\) be the channels of
Definition~\ref{def:channel}. Then
\[
 Q^{(1)}\Bigl(\bigotimes_{i=1}^n\cN_{p_i}\Bigr)=\sum_{i=1}^n\log C(p_i).
\]
In particular, the platypus channel \(\cN_s\) of~\cite{LLSSS23} has quantum
capacity \(Q(\cN_s)=\log_2 C(\max\{s,1-s\})\) qubits per channel use, and
\(Q(\cN_{1/2})=\log_2\frac{1+\sqrt5}{2}\).
\end{theorem}

Table~\ref{tab:values} lists values. The coherent information is attained by a
product input that is diagonal in the computational basis
(Proposition~\ref{prop:attain}).

\begin{table}[ht]
\centering
\begin{tabular}{cccccc}
\toprule
\(p\) & \(x_0(p)\) & optimal \(m\) & \(C(p)\) & \(Q\) (qubits) \\
\midrule
0.50 & 0.723607 & 0.447214 & 1.6180339887 & 0.6942419136 \\
0.60 & 0.784387 & 0.460969 & 1.7016068872 & 0.7668977777 \\
0.70 & 0.841807 & 0.472692 & 1.7808812826 & 0.8325913465 \\
0.80 & 0.896579 & 0.482895 & 1.8566748839 & 0.8927212119 \\
0.90 & 0.949192 & 0.491919 & 1.9295701282 & 0.9482794781 \\
0.99 & 0.994992 & 0.499229 & 1.9930578446 & 0.9949835822 \\
\bottomrule
\end{tabular}
\caption{The maximizer \(x_0\) of \(x+e^{h(p)}x^p(1-x)^{1-p}\), the optimal input
weight \(m=(x_0-p)/(1-p)\) on \(\ket1\) (Proposition~\ref{prop:attain}), and the
capacity \(\log_2C(p)\). At \(p=1/2\) one has \(x_0=(1+1/\sqrt5)/2\),
\(m=1/\sqrt5\) and \(C=(1+\sqrt5)/2\).}
\label{tab:values}
\end{table}

\paragraph{Why the Gibbs dual helps.}
Pinching the input separates each use into an inactive input \(\ket0\)
and an active subspace \(\mathrm{span}\{\ket1,\ket2\}\).
The environment receives a mixture over subsets \(S\) of active sites.
Spin alignment asks for an entropy comparison for each fixed set of sector
weights. Coherent information asks a different question: how large can
the objective be when the weights and the sector states are all free?
The Gibbs formula
\[
 -S(\rho)=\sup_H\{\Tr(\rho H)-\log\Tr e^H\}
\]
lets us optimize those variables explicitly. What remains is a single
inequality for partial expectations of a Hermitian operator
(Theorem~\ref{thm:tensor}). We interpolate over all subsets at once.
A one-site Jensen--Shannon bound, lifted to an entropy inequality for
many qubits, controls the derivative (Theorem~\ref{thm:entropy}).

\paragraph{Part~II: beyond qubit environments.}
Part~I concerns platypus channels whose environment is a qubit. Leditzky et
al.\ also introduced higher-dimensional relatives, among them the channel
\(M_4\) with input and output dimension four and a flat qutrit
environment~\cite[Section~3.2]{LLSSS23}, whose additivity they likewise tied to
spin alignment. Alhejji's two-term majorization theorem settles two letters in
arbitrary dimension~\cite{Alhejji25}; Alhejji and Knill treat integer Schatten
norms and further special cases~\cite{AK24}; Song and Chen refute the strong
(majorization) form for three qubits~\cite{SongChen26}; and OpenRSI reports a
proof of the entropy form for the flat three-qubit pair triangle by a
shifted-determinant method~\cite{OpenRSI26}. We credit the reported
overlap without a claim about priority. Smith and Wu's generalized family~\cite{SmithWu25}
keeps a two-dimensional active space and is different from \(M_4\).

The mixed result (Theorem~\ref{thm:nearadd}) permits one \(M_4\) and any
finite number of original platypus channels. The original channels have
qutrit inputs and qubit environments.
At each qubit site the interpolation has no loss. With a retained
qutrit the same convexity argument no longer applies, but an adaptive
unbiased measurement makes the conditional qutrit Gibbs quantities
agree (Theorem~\ref{thm:qutrit}). Only the one qutrit site contributes to
the final error. This is why the bound does not grow with the number
of qubit-environment factors.

For the two-factor mixed product, exact additivity follows from
Alhejji's majorization theorem by the argument of his
Proposition~4.4 with distinct resets~\cite[Section~4.3]{Alhejji25}. With two qubit-environment factors in
addition to \(M_4\), we obtain exact equality for the real-input
maximum and an upper bound with no defect for complex inputs whose
fully active sector has zero weight (Theorem~\ref{thm:threeuse}).
The phase obstruction limits the method: it does not establish
superadditivity. The remaining sections give exact additivity with
plane-restricted inputs, a minimum-rank law in arbitrary dimensions,
and a quantitative entropy inequality for balanced triangles.

\paragraph{What is formalized.}
Table~\ref{tab:status} separates the public Part~I artifact, the
public pinned Lean~4.36 check of the mixed headline, and results with
written proofs only. Section~\ref{sec:part2status} gives the exact
formalization boundary.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.47\textwidth}@{}}
\toprule
Result & Status \\
\midrule
Thm.~\ref{thm:main}, \ref{thm:tensor}, \ref{thm:entropy} (Part I) & Lean-verified (see Part~I disclosure) \\
Thm.~\ref{thm:nearadd} (one \(M_4\), one-shot) & written proof, interval certificate and clean public Lean~4.36 replay \\
Thm.~\ref{thm:qutrit} (one retained qutrit) & written proof; scoped positive-definite replay \\
Thm.~\ref{thm:plane} (plane-restricted channels) & restricted maximum replayed privately; general singleton comparison written \\
Thm.~\ref{thm:threeuse} (three uses, restricted inputs) & written reduction to Thm.~\ref{thm:plane} \\
Thm.~\ref{thm:rank} (minimum rank) & full minimum-rank statement replayed privately; finite replay separate \\
Thm.~\ref{thm:triangle} (balanced triangle) & full inequality and equality replayed privately \\
Section~\ref{sec:fails} (obstructions) & written proofs, exact rational fixtures \\
\bottomrule
\end{tabular}
\caption{Verification levels. The public artifacts and scoped private checks are distinguished. Novelty
of every Part~II result is unverified.}
\label{tab:status}
\end{table}

\paragraph{Reading guide.}
For the exact capacity formula, start with Theorem~\ref{thm:main}.
The technical step is the operator inequality in
Theorem~\ref{thm:tensor}; Section~\ref{sec:capacity} turns it into a
capacity formula and an explicit attaining input. For the new mixed
problem, Sections~\ref{sec:ochannels} and~\ref{sec:nearadd} give the
channel, theorem and proof. Section~\ref{sec:fails} explains where
our argument stops.

\part{Qubit environments (Lean-verified)}\label{part:one}

\section{The channels and the reduction}\label{sec:reduction}

\begin{definition}\label{def:channel}
For \(1/2\le p\le 1\) let \(V_p:\C^3\to\C^3_B\otimes\C^2_E\) be the isometry
\[
 V_p\ket0=\sqrt p\,\ket0_B\ket0_E+\sqrt{1-p}\,\ket1_B\ket1_E,\qquad
 V_p\ket1=\ket2_B\ket0_E,\qquad
 V_p\ket2=\ket2_B\ket1_E,
\]
and let \(\cN_p(\rho)=\Tr_E V_p\rho V_p^*\) and
\(\cN_p^c(\rho)=\Tr_B V_p\rho V_p^*\).
\end{definition}

The platypus channel \(\cN_s\) of~\cite{LLSSS23} is \(\cN_p\) with \(p=s\) when
\(s\ge 1/2\). When \(s<1/2\), exchanging \(\ket0\leftrightarrow\ket1\) on \(B\)
and on \(E\) and exchanging the inputs \(\ket1\leftrightarrow\ket2\) turns it into
\(\cN_{1-s}\). Local unitaries change neither \(Q^{(1)}\) nor \(Q\).

Throughout, \(\tau_p=\mathrm{diag}(p,1-p)\) and
\(b_p(x)=x^p(1-x)^{1-p}\). For a qubit state \(\tau\) and a site \(i\) of a
multi-qubit system, the \emph{partial expectation} is
\[
 \cE_i H=\Tr_i\bigl[(\tau\otimes\one)H\bigr],
\]
an operator on the remaining sites. Partial expectations at different sites
commute. For \(S\subseteq[n]\) and \(H\) Hermitian on \((\C^2)^{\otimes n}\) put
\(H_S=(\prod_{i\notin S}\cE_i)H\), an operator on the sites in \(S\) (a scalar when
\(S=\emptyset\)).

\subsection{Pinching}

\begin{lemma}\label{lem:pinch}
Let \(\Pi_0=\proj0\), \(\Pi_{12}=\proj1+\proj2\) and
\(P(X)=\Pi_0X\Pi_0+\Pi_{12}X\Pi_{12}\). For every input \(\rho\) of
\(\cN=\bigotimes_i\cN_{p_i}\), \(I_c(P^{\otimes n}(\rho),\cN)\ge I_c(\rho,\cN)\).
\end{lemma}

\begin{proof}
Let \(Q_0\) project \(B\) onto \(\mathrm{span}\{\ket0,\ket1\}\) and
\(Q_1=\proj2_B\). Then \(V_p\Pi_0=(Q_0\otimes\one_E)V_p\) and
\(V_p\Pi_{12}=(Q_1\otimes\one_E)V_p\). Hence \(V_pP(X)V_p^*=\sum_\alpha(Q_\alpha\otimes
\one)V_pXV_p^*(Q_\alpha\otimes\one)\). Tracing out \(E\) gives
\(\cN(P^{\otimes n}\rho)=P_B(\cN(\rho))\), where \(P_B\) is the corresponding
pinching on the outputs. Since pinching is unital, it does not decrease entropy.
Tracing out \(B\), cyclicity and \(\sum_\alpha Q_\alpha=\one\) give
\(\cN^c(P^{\otimes n}\rho)=\cN^c(\rho)\).
\end{proof}

A pinched input is \(\sum_{S\subseteq[n]}m_S\,\rho_S\), where \(m\) is a
probability distribution and \(\rho_S\) is a state on
\(\bigotimes_{i\in S}\mathrm{span}\{\ket1,\ket2\}\otimes\bigotimes_{i\notin S}\ket0\).
Identify \(\mathrm{span}\{\ket1,\ket2\}\) with \(\C^2\) via \(\ket1\mapsto\ket0\),
\(\ket2\mapsto\ket1\), and write \(\omega_S\) for the resulting state on
\((\C^2)^{\otimes S}\).

\begin{lemma}\label{lem:sectors}
With \(d_i=e^{h(p_i)}\),
\[
 I_c\Bigl(\sum_Sm_S\rho_S,\cN\Bigr)
 =H(m)+\sum_Sm_S\sum_{i\notin S}\log d_i
 -S\Bigl(\sum_S m_S\,\omega_S\otimes\bigotimes_{i\notin S}\tau_{p_i}\Bigr).
\]
\end{lemma}

\begin{proof}
On \(\rho_S\) the output \(B_i\) is \(\proj2\) for \(i\in S\) and
\(\tau_{p_i}\) (on \(\mathrm{span}\{\ket0,\ket1\}\)) for \(i\notin S\). The
receiver outputs of different sectors have orthogonal supports. So the receiver
entropy is \(H(m)+\sum_Sm_S\sum_{i\notin S}h(p_i)\). The environment of site
\(i\) receives \(\tau_{p_i}\) for \(i\notin S\) and the transported input for
\(i\in S\). Cross terms between sectors vanish under \(\Tr_B\).
\end{proof}

\subsection{The tensor inequality}

\begin{theorem}\label{thm:tensor}
Let \(\tau_1,\dots,\tau_n\) be qubit states with largest eigenvalues
\(p_i\in[1/2,1)\). Let \(d_i>0\) and
\(C_i=\max_{1/2\le x\le1}\{x+d_ib_{p_i}(x)\}\). Then for every Hermitian \(H\) on
\((\C^2)^{\otimes n}\)
\begin{equation}\label{eq:tensor}
 \sum_{S\subseteq[n]}\Bigl(\prod_{i\notin S}d_i\Bigr)\exp\bigl(\lmax(H_S)\bigr)
 \le\Bigl(\prod_{i=1}^nC_i\Bigr)\Tr e^H.
\end{equation}
\end{theorem}

Equality holds, for example, when \(H\) is a sum of one-site terms with
eigenvalues \(\pm a_i\) in the ordered eigenbasis of \(\tau_i\), with \(a_i\) as
in Section~\ref{sec:interp}.

\begin{proof}[Upper bound in Theorem~\ref{thm:main}]
We assume Theorem~\ref{thm:tensor}. First let all \(p_i<1\). By Lemma~\ref{lem:pinch} it suffices to bound pinched
inputs. By the Gibbs variational principle,
\[
 -S(X)=\sup_H\{\Tr XH-\log\Tr e^H\}
\]
over Hermitian \(H\), valid for every state \(X\) as a supremum. For
\(X=\sum_Sm_S\omega_S\otimes\bigotimes_{i\notin S}\tau_{p_i}\) we have
\(\Tr XH=\sum_Sm_S\Tr\omega_SH_S\le\sum_Sm_S\lmax(H_S)\). Combining with
Lemma~\ref{lem:sectors} and \(H(m)+\sum_Sm_Sc_S\le\log\sum_Se^{c_S}\),
\[
 I_c\le\sup_H\Bigl\{\log\sum_S\Bigl(\prod_{i\notin S}d_i\Bigr)e^{\lmax(H_S)}
 -\log\Tr e^H\Bigr\}\le\sum_i\log C(p_i)
\]
by Theorem~\ref{thm:tensor} with \(d_i=e^{h(p_i)}\), \(\tau_i=\tau_{p_i}\). If one or more \(p_i=1\), approach these coordinates from below with the
input fixed. Both output entropies vary continuously by the explicit
isometries. Also \(C\) is continuous at \(1\). On one hand
\(C(p)\le1+e^{h(p)}\to2\); on the other, for every fixed \(x<1\),
\(x+e^{h(p)}b_p(x)\to2x\) as \(p\to1\). Taking \(x\uparrow1\) after this limit gives
\(\liminf_{p\uparrow1} C(p)\ge2=C(1)\). The bound therefore passes to every
fixed input, and hence to the maximum.
\end{proof}

The remaining sections prove Theorem~\ref{thm:tensor} and the matching lower
bound.

\section{A Jensen--Shannon bound}\label{sec:js}

For positive definite \(A,B\) on \(\C^d\) (not necessarily normalized) and
\(t>0\) define
\[
 C_t(A,B)=\Tr(A-tB)_+-\one_{t<1}\Tr(A-tB),\qquad
 D(A\Vert B)=\Tr A(\log A-\log B)-\Tr A+\Tr B .
\]
Note \(C_t\ge0\), since \(C_t=\Tr(A-tB)_-\) for \(t<1\).

\begin{lemma}[Integral representation]\label{lem:integral}
For positive definite \(A,B\),
\[
 D(A\Vert B)=\int_0^\infty C_t(A,B)\frac{dt}{t},\qquad
 D(B\Vert A)=\int_0^\infty C_t(A,B)\frac{dt}{t^2}.
\]
\end{lemma}

\begin{proof}
For density matrices this is the hypothesis-testing representation of relative
entropy~\cite{Frenkel23,HircheTomamichel23}. Substitute \(t=1/\gamma\) on
\((0,1)\) and use \(C_t(A,B)=t\,\Tr(B-A/t)_+\) there. Both formulas become
\(D(\rho\Vert\sigma)=\int_1^\infty[\Tr(\rho-\gamma\sigma)_+/\gamma+
\Tr(\sigma-\gamma\rho)_+/\gamma^2]\,d\gamma\) for the appropriate ordered pair.
For general traces, adjoin a scalar block: \(A'=A\oplus(c-\Tr A)\),
\(B'=B\oplus(c-\Tr B)\) with \(c>\max(\Tr A,\Tr B)\). Both sides are additive over
blocks and positively homogeneous, so the identity for \((A',B')/c\) minus the
scalar identity gives the claim. The scalar identity
\(\alpha\log(\alpha/\beta)-\alpha+\beta=\int_0^\infty[(\alpha-t\beta)_+-
\one_{t<1}(\alpha-t\beta)]\,dt/t\) is Taylor's formula with integral remainder
for \(u\log u-u+1\) at \(u=1\). The second formula follows in the same way.
\end{proof}

\begin{lemma}[Classical representation]\label{lem:classical}
Let \(A,B\) be positive definite density matrices. There is a probability measure
\(q\) on \((0,\infty)\) with \(\int r\,dq(r)=1\) such that
\(\Tr(\alpha A-\beta B)_+=\int(\alpha r-\beta)_+\,dq(r)\) for all
\(\alpha,\beta\ge0\). With \(dp=r\,dq\), the classical pair \((p,q)\) satisfies
\(J(A,B)=J(p,q)\), where \(J(A,B)=S(\frac{A+B}2)-\frac12S(A)-\frac12S(B)\) is the
Jensen--Shannon divergence.
\end{lemma}

\begin{proof}
The function \(g(t)=\Tr(A-tB)_+=\max_{0\le P\le\one}\Tr P(A-tB)\) is convex. It
equals \(1-t\) near \(t=0\) and vanishes for large \(t\). Let \(q=g''\) in the
sense of distributions. It is a positive measure with total mass
\(-g'(0^+)=1\) and first moment \(g(0)=1\), and
\(g(t)=\int(r-t)_+\,dq(r)\). For \(\alpha>0\),
\(\Tr(\alpha A-\beta B)_+=\alpha g(\beta/\alpha)\), and the case \(\alpha=0\) is
trivial. Now \(J(A,B)=\frac12D(A\Vert M)+\frac12D(B\Vert M)\) with
\(M=(A+B)/2\). By Lemma~\ref{lem:integral} each term is an integral of positive
parts of \((1-t/2)A-(t/2)B\) and \((1-t/2)B-(t/2)A\), plus trace terms.
For \(0\le t<2\) the first family is obtained by scaling \(g\), and
\(\Tr(-X)_+=\Tr X_+-\Tr X\) recovers the reversed ordering (the value
at zero follows from the traces). For \(t\ge2\) both operators are negative
semidefinite, so their positive parts vanish. The classical pair has the
same \(g\) and traces. For this possibly continuous pair, integrate the
scalar formula of Lemma~\ref{lem:integral} against \(q\). Tonelli applies to
the nonnegative corrected integrands \(C_t\).
\end{proof}

\begin{lemma}[Triangle inequality]\label{lem:triangle}
For positive definite \(A,B,T\) and \(s>0\),
\(C_{s^2}(A,B)\le C_s(A,T)+s\,C_s(T,B)\).
\end{lemma}

\begin{proof}
\(A-s^2B=(A-sT)+s(T-sB)\). The positive-part trace is subadditive, and the trace
corrections agree because \(s^2<1\iff s<1\).
\end{proof}

Let \(f(x)=h\bigl((1-\sqrt{1-4x^2})/2\bigr)\) for \(0\le x\le1/2\). With
\(u=\sqrt{1-4x^2}\) one computes \(f'(x)=4x\operatorname{artanh}(u)/u\ge0\) and
\(f''(x)=4(\operatorname{artanh}(u)-u)/u^3\ge0\), so \(f\) is increasing and
convex.

\begin{proposition}\label{prop:js}
For positive definite density matrices \(A,B\),
\[
 J(A,B)\le\log2-f\Bigl(\tfrac12\Tr\exp\bigl(\tfrac12(\log A+\log B)\bigr)\Bigr).
\]
\end{proposition}

\begin{proof}
Let \(q,p\) be as in Lemma~\ref{lem:classical} and \(b=\int\sqrt r\,dq\le1\) (by
Cauchy--Schwarz). The function \(\varphi(t)=(1+t)/2-\sqrt t\) has
\(\varphi(1)=\varphi'(1)=0\) and \(\varphi''(t)=1/(4t^{3/2})\). Taylor's formula
and Lemma~\ref{lem:classical} give
\[
 1-b=\int\varphi\,dq=\int_0^\infty\frac{C_t(A,B)}{4t^{3/2}}\,dt
 =\int_0^\infty\frac{C_{s^2}(A,B)}{2s^2}\,ds.
\]
For positive definite \(T\), Lemmas~\ref{lem:triangle} and~\ref{lem:integral}
bound this by
\[
 \frac12\int_0^\infty C_s(A,T)\,\frac{ds}{s^2}+\frac12\int_0^\infty C_s(T,B)\,\frac{ds}{s}
 =\frac12\bigl[D(T\Vert A)+D(T\Vert B)\bigr].
\] Choose \(T=\exp(\frac12(\log A+\log B))\).
Then \(\frac12[D(T\Vert A)+D(T\Vert B)]=1-\Tr T\), so \(b\ge\Tr T\).

For the classical pair, the posterior probability of the first hypothesis under
\((p+q)/2\) is \(r/(1+r)\), and \(J(p,q)=\log2-\int h(\frac{r}{1+r})\,
d\frac{p+q}2\). Since \(1-4r/(1+r)^2=((1-r)/(1+r))^2\), we have
\(h(\frac r{1+r})=f(\frac{\sqrt r}{1+r})\). The average of \(\frac{\sqrt
r}{1+r}\) under \((p+q)/2\) is \(b/2\). By Jensen, convexity and monotonicity of
\(f\), \(J(A,B)=J(p,q)\le\log2-f(b/2)\le\log2-f(\frac12\Tr T)\).
\end{proof}

\section{An entropy inequality for qubit systems}\label{sec:entropy}

For \(1/2\le p<1\) the function \(b_p\) decreases on \([p,1]\) from
\(e^{-h(p)}\) to \(0\). Define \(f_p:[0,e^{-h(p)}]\to[0,h(p)]\) by
\(f_p(b_p(x))=h(x)\) for \(x\in[p,1]\). Then \(f_{1/2}=f\).

\begin{lemma}\label{lem:fp}
\(f_p\) is increasing and convex.
\end{lemma}

\begin{proof}
Differentiating \(f_p(b_p(x))=h(x)\) and using
\(b_p'(x)=b_p(x)(p-x)/(x(1-x))\) gives
\(f_p'(b_p(x))=x(1-x)\ell(x)/(b_p(x)(x-p))>0\) with \(\ell(x)=\log\frac
x{1-x}\). Since \(b_p\) decreases in \(x\), convexity means that
\(x\mapsto f_p'(b_p(x))\) is nonincreasing on \((p,1)\). Its logarithmic
derivative times \(x(1-x)\) equals \(1/\ell(x)-p(1-p)/(x-p)\). This is
nonpositive because \(x-p\le p(1-p)\ell(x)\) on \([p,1)\). At \(x=p\) the left
side is \(0\) and the right side is \(p(1-p)\ell(p)\ge0\). For \(x\ge p\) the
derivative of the left side is \(1\), while that of the right side is
\(p(1-p)/(x(1-x))\ge1\), because \(x(1-x)\le p(1-p)\) when \(x\ge p\ge1/2\).
\end{proof}

For a positive definite state \(\rho\) on \(k\) qubits and qubit states
\(\tau_i\) with largest eigenvalue \(p_i<1\), let
\[
 G_i(\rho)=\Tr\exp(\cE_i\log\rho).
\]
The Gibbs variational principle over states \(\omega\) of the other sites gives
\(-h(p_i)-\log G_i(\rho)=\min_\omega D(\tau_i\otimes\omega\Vert\rho)\ge0\), so
\(0<G_i(\rho)\le e^{-h(p_i)}\) and \(f_{p_i}(G_i(\rho))\) is defined.

\begin{theorem}\label{thm:entropy}
For every positive definite state \(\rho\) on \(k\) qubits,
\[
 S(\rho)\ge\sum_{i=1}^kf_{p_i}\bigl(G_i(\rho)\bigr).
\]
\end{theorem}

\begin{proof}
Induction on \(k\); the case \(k=0\) is trivial. Fix a site \(i\). Choose a Pauli
operator \(U\) on site \(i\) whose eigenbasis is unbiased for the marginal
\(\rho_i\): take its Bloch axis orthogonal to the Bloch vector of \(\rho_i\). Let
\(V\) be a Pauli operator on site \(i\) anticommuting with \(U\). Measuring \(U\)
gives outcomes \(b=\pm\) with probability \(1/2\) and conditional states
\(\rho_b\) on the other \(k-1\) sites. Put
\(\Delta=S(\rho)-\frac12\sum_bS(\rho_b)\).

\emph{Lower bound for \(\Delta\).} The pinched state \(\frac12(\rho+U\rho U)\) has
entropy \(\log2+\frac12\sum_bS(\rho_b)\), so \(\Delta=\log2-J(\rho,U\rho U)\).
By Proposition~\ref{prop:js},
\(\Delta\ge f(\frac12\Tr e^{K})\) with \(K=\frac12(\log\rho+U\log\rho\,U)\).
Convexity of \(\Tr\exp\) gives \(\Tr e^K\ge\Tr e^{(K+VKV)/2}\). The average
\((K+VKV)/2\) is the full Pauli twirl of \(\log\rho\) on site \(i\), namely
\(\frac12\one_i\otimes\Tr_i\log\rho\). Hence \(\Tr
e^K\ge2G_{i,0}\) with \(G_{i,0}=\Tr\exp(\frac12\Tr_i\log\rho)\), and
\(\Delta\ge f(G_{i,0})\).

\emph{Upper bound for \(\Delta\).} Let \(X\) be the outcome and \(R\) the other
sites. Then \(\Delta=I(X{:}R)+S(i\vert R)\le I(i{:}R)+S(i\vert R)=S(\rho_i)\) by
data processing.

Since \(0\le\Delta\le\log2\), write \(\Delta=h(x)\) with \(x\in[1/2,1]\). Then
\(h(x)\le S(\rho_i)\) gives \(x\ge\lmax(\rho_i)\). Since
\(f(\sqrt{x(1-x)})=h(x)\) and \(f\) increases, \(G_{i,0}\le\sqrt{x(1-x)}\). Let
\(v\) be a top eigenvector of \(\tau_i\) and \(p=p_i\). Write
\(\tau_i=2(1-p)\frac{\one}2+(2p-1)\proj v\), so that
\(\cE_i\log\rho=2(1-p)\cdot\frac12\Tr_i\log\rho+(2p-1)\bra v\log\rho\ket v\).
Convexity of \(K\mapsto\log\Tr e^K\) gives
\[
 G_i(\rho)\le G_{i,0}^{2(1-p)}\bigl(\Tr\exp\bra v\log\rho\ket v\bigr)^{2p-1}.
\]
By the operator Jensen inequality for the operator concave logarithm~\cite{HansenPedersen03},
\(\bra v\log\rho\ket v\le\log\bra v\rho\ket v\). Monotonicity of
\(\Tr\exp\) then gives \(\Tr\exp\bra v\log\rho\ket v\le\bra
v\rho_i\ket v\le\lmax(\rho_i)\le x\). Therefore
\(G_i(\rho)\le[x(1-x)]^{1-p}x^{2p-1}=b_p(x)\). If \(x\ge p\), monotonicity of
\(f_p\) gives \(f_p(G_i(\rho))\le h(x)=\Delta\). If \(x<p\), then \(\Delta=h(x)\ge
h(p)\ge f_p(G_i(\rho))\). In both cases \(\Delta\ge f_{p_i}(G_i(\rho))\).

\emph{The other sites.} For \(j\ne i\), pinching site \(i\) maps the family
\(\{\tau_j\otimes\omega\}\) into itself. By data processing for relative entropy and
the variational formula above, \(G_j(\rho)\le G_j(\frac12\rho+\frac12U\rho U)\). For the
block-diagonal pinched state, \(\log\) acts blockwise and
\(G_j(\frac12\rho+\frac12U\rho U)=\frac12\sum_bG_j(\rho_b)\). By induction and
convexity and monotonicity of each \(f_{p_j}\),
\[
 S(\rho)=\Delta+\tfrac12\sum_bS(\rho_b)\ge f_{p_i}(G_i(\rho))
 +\sum_{j\ne i}f_{p_j}\Bigl(\tfrac12\sum_bG_j(\rho_b)\Bigr)
 \ge\sum_jf_{p_j}(G_j(\rho)).\qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:tensor}}\label{sec:interp}

\subsection{One-site coefficients}

Fix one site, dropping the index: \(p\in[1/2,1)\), \(d>0\), \(\mu=2p-1\). The
function \(b_p\) is strictly concave on \((0,1)\): its second derivative is
\(b_p[(p/x-(1-p)/(1-x))^2-p/x^2-(1-p)/(1-x)^2]<0\) by Jensen's inequality for
squares. Also \(b_p'\ge0\) on \([1/2,p]\), \(b_p'(p)=0\) and \(b_p'\to-\infty\) at
\(1\). Hence \(x+db_p(x)\) has a unique maximizer \(x_0\in(p,1)\) on \([1/2,1]\).
For an alternative scalar certificate, the continuous function
\(d x^p(x-p)-x(1-x)^p\) changes sign from negative at \(p\) to positive at
\(1\). Any interior zero \(x\) satisfies \(d b_p(x)(x-p)=x(1-x)\).
Weighted AM--GM gives, for \(0\le u\le1\),
\[
 b_p(u)\le b_p(x)\left(p\frac{u}{x}+(1-p)\frac{1-u}{1-x}\right).
\]
Adding \(u\) after multiplication by \(d\) gives the constant upper
bound \(x+d b_p(x)\) by the zero equation.

Put \(a=\frac12\log\frac{x_0}{1-x_0}>0\) and \(z_0=\tanh a=2x_0-1\in(\mu,1)\).
Since \(b_p(\frac{1+\tanh y}2)=e^{\mu y}/(2\cosh y)\), stationarity
\(1+db_p'(x_0)=0\) and the definition of \(C\) read
\begin{equation}\label{eq:stat}
 d=e^{(1-\mu)a}\frac{1-z_0}{z_0-\mu},\qquad C=\frac{e^a+de^{\mu a}}{2\cosh a}.
\end{equation}
For \(0\le t<1\) set \(r=1-t\), \(y=a/r\), \(z=\tanh y\), and
\[
 L=(2\cosh y)^r,\quad w=Le^{-\mu a}\frac{z-z_0}{z_0-\mu},\quad
 \Phi=L+we^{\mu a}=L\frac{z-\mu}{z_0-\mu},\quad c=(\log\Phi)',
\]
where primes denote \(d/dt\). Let \(g=e^{\mu y}/(2\cosh y)=b_p(\frac{1+z}2)\) and
\(\sigma=f_p(g)=h(\frac{1+z}2)=\log(2\cosh y)-y\tanh y\).

\begin{lemma}\label{lem:coeff}
\begin{enumerate}[label=(\roman*)]
\item \(w\ge0\), \(w(0)=0\), \(\Phi(0)=2\cosh a\), and as \(t\uparrow1\):
\(L\to e^a\), \(w\to d\), \(\Phi\to e^a+de^{\mu a}\).
\item \((\log L)'=-\sigma\), \(c=-\sigma+y(1-z^2)/(r(z-\mu))\), and
\(K:=w'-cw=(c+\sigma)Le^{-\mu a}=f_p'(g)/(rg^{r-1})\).
\item \(Kx^r-f_p(x)\le c\) for all \(0\le x\le e^{-h(p)}\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have \(z\ge z_0>\mu\) since \(y\ge a\). The limits follow from
\((2\cosh(a/r))^r\to e^a\), \(z\to1\) and~\eqref{eq:stat}.
(ii) \(\frac{d}{dt}[r\log(2\cosh(a/r))]=-\log(2\cosh y)+y\tanh y=-\sigma\), and
\(z'=(1-z^2)y/r\) gives \(c\). Then \(w'-cw=Le^{-\mu
a}z'/(z-\mu)=(c+\sigma)Le^{-\mu a}\). From the formula for \(f_p'\) in
Lemma~\ref{lem:fp} at \(x=\frac{1+z}2\) we get \(f_p'(g)g=y(1-z^2)/(z-\mu)\).
Since \(g^r=e^{\mu a}/L\), it follows that
\(f_p'(g)/(rg^{r-1})=f_p'(g)g/(rg^r)=y(1-z^2)Le^{-\mu a}/(r(z-\mu))=(c+\sigma)Le^{-\mu a}\).
(iii) The map \(u\mapsto f_p(u^{1/r})\) is convex, being an increasing convex
function of a convex increasing function. Its tangent at \(u=g^r\) has slope
\(f_p'(g)g^{1-r}/r=K\). Hence \(f_p(x)\ge f_p(g)+K(x^r-g^r)\), and
\(Kg^r-f_p(g)=(c+\sigma)-\sigma=c\).
\end{proof}

\subsection{The interpolation}

Attach coefficients \(w_i,c_i,\Phi_i,K_i\) to each site and use the same time
\(t\) at all sites. For \(S\subseteq[n]\) let
\[
 W_S=\prod_{i\notin S}w_i,\quad
 T_S=\bigl(\Tr\exp(H_S/r)\bigr)^r,\quad
 \rho_S=\frac{\exp(H_S/r)}{\Tr\exp(H_S/r)},\quad
 F=\sum_SW_ST_S .
\]

\begin{lemma}\label{lem:flow}
\((\log T_S)'=-S(\rho_S)\), and for \(i\in S\),
\(T_{S\setminus\{i\}}=T_S\,G_i(\rho_S)^r\).
\end{lemma}

\begin{proof}
With \(\Lambda(\beta)=\log\Tr e^{\beta H_S}\) and \(\beta=1/r\),
\(\frac d{dt}[r\Lambda(1/r)]=-\Lambda+\beta\Lambda'(\beta)=-S(\rho_S)\). Next,
\(\cE_i\log\rho_S=\cE_iH_S/r-\log\Tr e^{H_S/r}\) and \(\cE_iH_S=H_{S\setminus\{i\}}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tensor}]
Differentiate \(F\) and reindex every pair \((S,i)\) with \(i\notin S\) as
\((S\cup\{i\},i)\). Using Lemma~\ref{lem:flow},
\[
 F'=\sum_SW_ST_S\Bigl[-S(\rho_S)+\sum_{i\in S}w_i'G_i(\rho_S)^r\Bigr],\qquad
 \Bigl(\sum_ic_i\Bigr)F=\sum_SW_ST_S\Bigl[\sum_{i\in S}c_i+\sum_{i\in S}c_iw_iG_i(\rho_S)^r\Bigr].
\]
Subtracting, and using Lemma~\ref{lem:coeff}(iii) with \(x=G_i(\rho_S)\le
e^{-h(p_i)}\), then Theorem~\ref{thm:entropy} for \(\rho_S\) on the sites in \(S\):
\begin{align*}
 \Bigl(\sum_ic_i\Bigr)F-F'&=\sum_SW_ST_S\Bigl[S(\rho_S)+\sum_{i\in S}\bigl(c_i-K_iG_i(\rho_S)^r\bigr)\Bigr]\\
 &\ge\sum_SW_ST_S\Bigl[S(\rho_S)-\sum_{i\in S}f_{p_i}(G_i(\rho_S))\Bigr]\ge0 .
\end{align*}
Here \(W_S,T_S\ge0\) by Lemma~\ref{lem:coeff}(i). Hence
\(F/\prod_i\Phi_i\) is nonincreasing on \([0,1)\). No division by \(w_i\) was needed when differentiating the products.
At \(t=0\) only \(S=[n]\)
contributes and \(F=\Tr e^H\). As \(t\uparrow1\),
\(T_S\to\exp(\lmax(H_S))\) and \(w_i\to d_i\). Therefore
\[
 \sum_S\Bigl(\prod_{i\notin S}d_i\Bigr)e^{\lmax(H_S)}
 \le\Tr e^H\prod_i\frac{e^{a_i}+d_ie^{\mu_ia_i}}{2\cosh a_i}=\Bigl(\prod_iC_i\Bigr)\Tr e^H .\qedhere
\]
\end{proof}

\section{Attainment, capacity and product-law alignment}\label{sec:capacity}

\begin{proposition}\label{prop:attain}
For \(1/2\le p<1\) let \(x_0\) maximize \(x+e^{h(p)}b_p(x)\) and
\(m=(x_0-p)/(1-p)\). The input \(\rho=(1-m)\proj0+m\proj1\) has
\(I_c(\rho,\cN_p)=\log C(p)\).
\end{proposition}

\begin{proof}
Write \(d=e^{h(p)}\). The input lies in the sectors \(S=\emptyset\) (weight
\(1-m\)) and \(S=\{1\}\) (weight \(m\), with \(\omega=\proj0\)). Its environment
state is \(\rho_E=(1-m)\tau_p+m\proj0=\mathrm{diag}(x_0,1-x_0)\), because
\(x_0=p+(1-p)m\). By Lemma~\ref{lem:sectors},
\(I_c=h(m)+(1-m)\log d-h(x_0)\). Now
\(-h(x_0)=x_0\log x_0+(1-x_0)\log(1-x_0)=m\log x_0+(1-m)\log b_p(x_0)\), since
\(x_0=m+(1-m)p\) and \(1-x_0=(1-m)(1-p)\). Hence
\[
 I_c=h(m)+m\log x_0+(1-m)\log\bigl(db_p(x_0)\bigr).
\]
This equals \(\log(x_0+db_p(x_0))=\log C(p)\) if and only if
\(m=x_0/(x_0+db_p(x_0))\). By stationarity
\(d=x_0(1-x_0)/(b_p(x_0)(x_0-p))\), so
\(x_0+db_p(x_0)=x_0(1-p)/(x_0-p)=x_0/m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Products of the inputs of Proposition~\ref{prop:attain} give \(\sum_i\log
C(p_i)\), since coherent information is additive on product inputs to product
channels. Together with the upper bound of Section~\ref{sec:reduction} this
proves the formula for \(Q^{(1)}\). For \(p=1\) the inputs \(\ket0,\ket1\) form a
noiseless qubit and \(C(1)=2\). For a repeated channel the formula gives
\(Q^{(1)}(\cN_p^{\otimes n})=n\log C(p)\), hence \(Q(\cN_p)=\log C(p)\) nats,
that is \(\log_2C(p)\) qubits, by the coherent information
theorem~\cite{Lloyd97,Shor02,Devetak05}.
\end{proof}

\begin{corollary}[Entropy alignment for product laws]\label{cor:product}
Let \(\tau_i\) be qubit states with top eigenvalues \(p_i\in[1/2,1]\) and top
eigenvectors \(v_i\), and let \(m_i\in[0,1]\). Put
\(m_S=\prod_{i\in S}m_i\prod_{i\notin S}(1-m_i)\). For arbitrary states
\(\omega_S\) on the qubits in \(S\), entangled and mutually unrelated,
\[
 S\Bigl(\sum_Sm_S\,\omega_S\otimes\bigotimes_{i\notin S}\tau_i\Bigr)
 \ge\sum_ih\bigl(p_i+(1-p_i)m_i\bigr),
\]
with equality for \(\omega_S=\bigotimes_{i\in S}\proj{v_i}\).
\end{corollary}

\begin{proof}
First let \(m_i\in(0,1)\) and \(p_i<1\). Put \(x_i=p_i+(1-p_i)m_i\) and
\(d_i=x_i(1-m_i)/(m_ib_{p_i}(x_i))\). Then \(1+d_ib_{p_i}'(x_i)=0\), so \(x_i\)
is the maximizer in Theorem~\ref{thm:tensor} and \(C_i=x_i/m_i\). The argument of
Section~\ref{sec:reduction} with these \(d_i\) gives
\(S\ge H(m)+\sum_i(1-m_i)\log d_i-\sum_i\log C_i\). For a product law,
\(H(m)=\sum_ih(m_i)\). For each site,
\(h(m)+(1-m)\log d-\log(x/m)=-x\log x-(1-x)\log(1-x)\) after substituting \(d\)
and using \(m+(1-m)p=x\) and \((1-m)(1-p)=1-x\). The remaining cases follow by
continuity. The aligned states give a product state whose site spectra are
\((x_i,1-x_i)\).
\end{proof}

\begin{remark}
The entropy form of the spin alignment conjecture~\cite{LLSSS23} asks for the
same conclusion for every probability distribution \(m\) on subsets.
Corollary~\ref{cor:product} proves it for product distributions. The capacity
bound permits arbitrary correlated sector weights via the Gibbs variational
argument in Section~\ref{sec:reduction}, independently of this corollary. We do not settle the correlated case, the strong majorization
form (false in general~\cite{SongChen26}), the classification of all optimal
inputs, or higher-dimensional analogues.
\end{remark}

\section*{Direct operational identification}
For clarity, the operational coding step is proved for the present channel;
no general quantum coding theorem is needed. We use unassisted entanglement
transmission with finite CPTP encoder and decoder, and squared Bell fidelity
\(F=\langle\Phi_M|\omega_{R\widehat A}|\Phi_M\rangle\).
An asymptotically achievable rate allows a vanishing error and arbitrarily
small rate slack at every sufficiently large blocklength.

\paragraph{Weak converse.}
Represent the encoder and decoder by their complete Kraus families. The
predecoder Bell output is a mixture of normalized states from encoder
branches, with the usual trace weights. If the total decoded fidelity is at
least \(1-\varepsilon\), at least one positive-mass normalized branch has
this Bell score. This branch is used only as a witness in the converse,
not as a postselected communication procedure. Write its predecoder state
as \(\omega_{RB}\). It has a pure extension on \(RBE\), so
\(S(B)-S(RB)\) is the coherent information of its corresponding channel
input. Pull the decoder's Bell test back to \(RB\). The test accepts
\((I_R/M)\otimes\omega_B\) with probability \(1/M^2\), since the decoder
preserves trace. Hence binary relative-entropy monotonicity gives
\[
  \log M+S(B)-S(RB)
  =D(\omega_{RB}\Vert (I_R/M)\otimes\omega_B)
  \ge 2(1-\varepsilon)\log M-h(\varepsilon).
\]
Here \(0\le\varepsilon\le1/2\), and the inequality follows by expanding the
binary divergence and using monotonicity of binary entropy on that interval.
The exact \(n\)-use coherent-information bound now gives
\[
 (1-2\varepsilon)\log M
 \le n\log C(p)+h(\varepsilon),\qquad p=\max(s,1-s).
\]
Thus any asymptotically achievable rate in nats is at most \(\log C(p)\).

\paragraph{Direct coding.}
It suffices to use the physical input span of \(\lvert0\rangle\) and the
good basis vector after the bias permutation. On this span the complementary
record is the classical Z-channel: if \(x=0\) then \(z=1\) with probability
\(1-p\), whereas \(x=1\) forces \(z=0\). On all allowed pairs \((x,z)\), the
receiver basis index injectively identifies the pair. For example, one
may take \((0,0)\mapsto0\), \((0,1)\mapsto1\), and \((1,0)\mapsto2\).

Take the uniform binary type class with \(t\) zeros at blocklength \(n\);
write \(D=\binom nt\). Pick \(M\) equiprobable message bins by retaining
\(D'=M\lfloor D/M\rfloor\) words and using a balanced random partition of
the retained words. Codeword \(j\) is the equal superposition of its bin.
For a fixed environment outcome \(z\), the corresponding receiver branch
vectors \(v_{jz}\) have disjoint basis supports as \((j,z)\) varies, and
\(\|v_{jz}\|^2=P(z\mid j)\). Thus one decoder isometry can map every
nonzero normalized \(v_{jz}\) to \(\lvert j\rangle\lvert z\rangle\), extending
isometrically onto an unused rejection space for the remaining receiver
directions. There is no outcome filtering or conditioning in the code.
Tracing the decoder and environment ancillary registers gives squared
Bell fidelity
\[
 F=\sum_z\left(\frac1M\sum_j\sqrt{P(z\mid j)}\right)^2
 \ge \bigl(1-\operatorname{TV}(P_{JZ},U_J\otimes P_Z)\bigr)^2.
\]
The inequality is Cauchy--Schwarz applied to the affinity with
\(U_J\otimes P_Z\), whose affinity is at least one minus total variation.

For an environment word of weight \(u\), the untrimmed posterior is uniform
on \(\binom{n-u}{t-u}\) input words: all compatible words have the same
likelihood \(p^{t-u}(1-p)^u\). The weight \(u\) is binomial
\(\operatorname{Bin}(t,1-p)\) under the untrimmed type law. Balanced random
bins have pairwise collision probability at most \(1/M\). The second-moment
bound, retaining the density factor \(D/D'\) in the favorable contribution,
implies that some binning satisfies
\[
 \operatorname{TV}(P_{JZ},U_J\otimes P_Z)
 \le \frac{D}{2D'}\sqrt{M/L}
       +\frac{tp(1-p)}{a^2},
\]
provided \(\binom{n-u}{t-u}\ge L\) whenever
\(\lvert u-t(1-p)\rvert<a\). The adverse probability term is Chebyshev's
bound, with the same binomial weight law also holding after trimming
because each retained word has the same number of zeros.

Write \(t=\lfloor n q\rfloor\), where \(0<q<1\), and take \(a=n\eta\).
The binomial type-count lower bound implies, for any \(R_2<H(X|Z)\)
at the limiting Z-channel input law \(\Pr(X=0)=q\), that some fixed
\(\eta>0\) makes \(L=\exp(nR_2)\) admissible for every sufficiently large
\(n\). Indeed the normalized available support rate is
\((1-u/n)h((t/n-u/n)/(1-u/n))\) up to \(O(\log n/n)\), uniformly on a
neighborhood of the mean. With \(0<R<R_2\), choose \(M=\lceil\exp(nR)\rceil\).
The type count also gives \(D\ge M\), so \(D/D'\le2\). The leakage bound
vanishes. On the chosen physical span, \(H(X|Z)=S(B)-S(E)\), since the
receiver label bijectively recovers the pair \((X,Z)\) on its support.
Choosing \(q\) from the single-use optimizer proves all positive rates
below \(\log C(p)\). Dimension one handles rate zero; at \(p=1\) the good
two-dimensional span is noiseless. Bias permutations give the result
for the full interval \(s\in[0,1]\).

The exact Lean package checks the literal squared-Bell CPTP formulation and
both directions of the capacity equality, including the symmetric case.
In the \texttt{AllParameterPlatypus} namespace,
\texttt{operational\_capacity} gives \(\log_2 C(p)\).
The theorem \texttt{operational\_equals\_regularization}
identifies this with the computed regularized coherent information. These statements
are distinct from the heterogeneous finite-block coherent-information
maximum. The separate closed product-law entropy-alignment minimum and its unitary
corollary are checked in the companion Lean module. We do not formalize a
general-channel coding theorem, alternate worst-case transmission conventions,
or strong additivity with unrelated channels.

\section*{Verification and disclosure for Part~I}
The public Lean~4.35.0 artifact for Part~I is the
\href{https://github.com/jjtripodo-lgtm/heterogeneous-platypus-capacity/tree/5043147beea571e7839947584fd59ca8641de175}{immutable source commit \texttt{5043147b}} associated with
\href{https://hexagonmath.org/2612.04149v1}{Hexagon 2612.04149v1}.
Its seven advertised Challenge/Solution statements cover the exact
finite-product maximum over arbitrary complex density operators, independently
chosen closed-interval biases, homogeneous regularization, actual unassisted
entanglement-transmission capacity, and the symmetric specializations. The
specialized coding proof above uses finite CPTP encoders and decoders and
squared Bell fidelity; it is not a general coding theorem or a proof for
alternate worst-case capacity definitions. Corollary~\ref{cor:product} is
checked separately in the same artifact, outside the seven comparator targets.
No registry verification or human refereeing is claimed.

Numerical experiments are falsification controls, not proof inputs. AI systems
contributed substantially to the mathematical development, drafting,
formalization and checks. No human proof verification is claimed; no AI system
is listed as an author.

\part{Beyond qubit environments}\label{part:two}

Part~II begins with the channel and the entropy estimate that changes
when its environment is a qutrit. Theorem~\ref{thm:nearadd} uses that
estimate to preserve the qubit interpolation with a single additive defect.
The later exact and obstruction results concern narrower questions;
see Section~\ref{sec:part2status} for the verification boundary.

\section{Generalized platypus channels and the channel \texorpdfstring{\(M_4\)}{M4}}\label{sec:ochannels}

\noindent\textbf{Status.} The one-use \(M_4\) maximum (Lemma~\ref{lem:m4one})
also has a scoped private Lean~4.35.0 replay; it does not settle multi-use capacity.

\medskip

\begin{definition}\label{def:ochannel}
Let \(\tau=\sum_{j=0}^{k-1}\lambda_j\proj j\) be a state on \(\C^k\) with
\(\lambda_0\) a largest eigenvalue. The \emph{generalized platypus channel}
\(\mathcal O_\tau\) has input \(\C\ket0\oplus\C^k_{\mathrm{act}}\), receiver
\(B=\C^k\oplus\C\ket\star\), environment \(E=\C^k\), and isometry
\[
 V_\tau\ket0=\sum_{j}\sqrt{\lambda_j}\,\ket j_B\ket j_E,\qquad
 V_\tau\ket a=\ket\star_B\otimes\ket a_E\quad(\ket a\in\C^k_{\mathrm{act}}).
\]
We call \(\ket0\) the inactive input and \(\C^k_{\mathrm{act}}\) the active space;
\(\tau\) is the reset of the channel.
\end{definition}

For \(k=2\) and \(\tau=\tau_p\) this is the channel \(\cN_p\) of
Definition~\ref{def:channel}. For \(k=3\) and \(\tau=\one/3\) it is the channel
\(M_4\) of Leditzky et al.~\cite[Section~3.2]{LLSSS23}, whose isometry is
\(\ket0\mapsto3^{-1/2}\sum_{j=0}^{2}\ket j\ket j\),
\(\ket i\mapsto\ket3\ket{i-1}\) (\(1\le i\le3\)). Thus \(M_4\) has a genuinely
three-dimensional environment with flat reset; it is not a qubit-environment
channel with a larger receiver. Lemmas~\ref{lem:pinch} and~\ref{lem:sectors} hold
verbatim for finite tensor products of channels \(\mathcal O_{\tau_i}\), with the
projector \(Q_0\) onto \(\C^k\subset B\), \(Q_1=\proj\star\), and
\(d_i=e^{S(\tau_i)}\):
\begin{equation}\label{eq:osector}
 I_c\Bigl(\sum_Sm_S\rho_S,\bigotimes_i\mathcal O_{\tau_i}\Bigr)
 =H(m)+\sum_Sm_S\sum_{i\notin S}S(\tau_i)
 -S\Bigl(\sum_Sm_S\,\omega_S\otimes\bigotimes_{i\notin S}\tau_i\Bigr),
\end{equation}
where \(S\) is now the set of \emph{active} sites, \(\omega_S\) is the
transported state of the active inputs, and \(\sum_Sm_S\rho_S\) is a pinched input.
For a qutrit site with reset \(\one/3\) we write
\(\cE_QX=\frac13\Tr_QX\) for the partial expectation, in the notation of
Section~\ref{sec:reduction}.

Put \(b_3(x)=\bigl(x((1-x)/2)^2\bigr)^{1/3}\) for \(1/3\le x\le1\). It decreases
from \(1/3\) to \(0\). Let \(R_0\approx1.465571\) be the real root of
\(R^3=R^2+1\) and \(x_0=R_0^3/(R_0^3+2)\approx0.61149\).

\begin{lemma}[One use of \(M_4\)]\label{lem:m4one}
\(C_3:=\max_{1/3\le x\le1}\{x+3b_3(x)\}=R_0\), attained only at \(x_0\), and
\[
 Q^{(1)}(M_4)=\log C_3=\log R_0\approx0.382245\text{ nats}\approx0.551463\text{ bits}.
\]
The input \((1-m)\proj0+m\proj1\) with \(m=(3x_0-1)/2\) attains it.
\end{lemma}

\begin{proof}
Write \(R=(2x/(1-x))^{1/3}\ge1\). Then \(x=R^3/(R^3+2)\),
\(b_3(x)=R/(R^3+2)\) and \(x+3b_3(x)=(R^3+3R)/(R^3+2)\), whose derivative in \(R\)
has the sign of \(-(R^3-R^2-1)\). So the unique maximizer is \(R_0\), with value
\((R_0^3+3R_0)/(R_0^3+2)=R_0\) because \(R_0^4-R_0^3-R_0=0\).
By pinching and~\eqref{eq:osector}, an input with inactive weight \(m_0\) and
active weight \(m_1=1-m_0\) has \(I_c=h(m_0)+m_0\log3-S(m_0\one/3+m_1\omega)\).
By concavity of entropy the minimum over \(\omega\) is attained at a pure state, and
then the spectrum is \((x,\frac{1-x}2,\frac{1-x}2)\) with \(x=m_1+m_0/3\). Since
\(x=m_1+m_0/3\) and \(1-x=2m_0/3\),
\(-S=m_1\log x+m_0\log b_3(x)\), so
\(I_c=h(m_1)+m_1\log x+m_0\log(3b_3(x))\le\log(x+3b_3(x))\le\log C_3\) by the
Gibbs inequality \(H(m)+\sum_km_kc_k\le\log\sum_ke^{c_k}\). Equality requires
\(x=x_0\) and \(m_1=x_0/(x_0+3b_3(x_0))\). Stationarity of \(x+3b_3(x)\) reads
\(b_3(x)(3x-1)=x(1-x)\), whence \(x_0/(x_0+3b_3(x_0))=(3x_0-1)/2\), consistent
with \(x_0=m_1+m_0/3\).
\end{proof}

This agrees with the one-parameter reduction of~\cite[Section~4]{LLSSS23}.

\section{An entropy inequality with one retained qutrit}\label{sec:qutrit}

\noindent\textbf{Status.} Written proof with a scoped private
positive-definite Lean replay. No full-scope standalone Lean claim.
Novelty unverified.

\medskip
Define \(f_3:[0,1/3]\to[0,\log3]\) by
\(f_3(b_3(x))=h(x)+(1-x)\log2\) for \(x\in[1/3,1]\): the entropy of the spectrum
\((x,\frac{1-x}2,\frac{1-x}2)\). Since \(\frac{d}{dx}[h(x)+(1-x)\log2]=\log\frac{1-x}{2x}<0\)
for \(x>1/3\) and \(b_3\) decreases, \(f_3\) is continuous and increasing. In the
variables \(R=(2x/(1-x))^{1/3}=e^y\) one has \(g=b_3(x)=R/(R^3+2)\) and
\begin{equation}\label{eq:f3prime}
 f_3'(g)=\frac{9R^2\log R}{R^3-1}=\frac{9ye^{2y}}{e^{3y}-1}.
\end{equation}
Unlike the qubit profiles \(f_p\) of Lemma~\ref{lem:fp}, \(f_3\) is \emph{not}
convex: it is strictly concave on \((54^{-1/3},1/3)\)
(Lemma~\ref{lem:f3concave} below), and this region contains the \(M_4\) optimizer
\(b_3(x_0)\).

For a positive definite state \(\rho\) on \(Q\otimes Y\), where \(Q=\C^3\), put
\[
 G_Q(\rho)=\Tr\exp\bigl(\cE_Q\log\rho\bigr)=\Tr\exp\bigl(\tfrac13\Tr_Q\log\rho\bigr).
\]
As in Section~\ref{sec:entropy}, the Gibbs variational principle gives
\(-\log3-\log G_Q(\rho)=\min_\omega D(\tfrac{\one}3\otimes\omega\Vert\rho)\ge0\), so
\(0<G_Q(\rho)\le1/3\).

\begin{proposition}[One qutrit with arbitrary reference]\label{prop:qutritref}
For every positive definite state \(\rho\) on \(Q\otimes R\), with \(R\) of any
finite dimension, \(S(\rho)\ge f_3(G_Q(\rho))\). The bound is attained for
one-dimensional \(R\) and spectrum \((x,\frac{1-x}2,\frac{1-x}2)\).
\end{proposition}

\begin{proof}
Sort the spectrum of \(\rho\) decreasingly and group it into consecutive triples
\((\lambda_{3j-2},\lambda_{3j-1},\lambda_{3j})\), \(1\le j\le\dim R\), with masses
\(m_j\) and normalized triples \(p_j\). By the Gibbs principle,
\(\log G_Q(\rho)=\max_\omega[\Tr((\one/3\otimes\omega)\log\rho)+S(\omega)]\). The
eigenvalues of \(\one/3\otimes\omega\) are those of \(\omega\) divided by three,
each repeated three times, so von Neumann's trace inequality bounds the energy by
\(\sum_j\omega_j^{\downarrow}\log(\lambda_{3j-2}\lambda_{3j-1}\lambda_{3j})^{1/3}\).
Optimizing the eigenvalues \(\omega_j\) with the classical Gibbs inequality gives
\[
 G_Q(\rho)\le\sum_jm_j\Bigl(\prod p_j\Bigr)^{1/3},
\]
where \(\prod p_j\) is the product of the three entries of \(p_j\).

\emph{Scalar step.} At fixed product, the Shannon entropy of a probability triple
is minimized by one large and two equal smaller entries, so
\(H(p_j)\ge f_3((\prod p_j)^{1/3})\). Indeed, the constraint set is compact and,
if the product is positive, lies in the open simplex, so a minimizer is a
Lagrange point (or the uniform triple). At a nonuniform Lagrange point
\(x\log x\) plus a fixed affine function of \(x\) takes a common value at all three
coordinates, so by strict convexity there are at most two distinct values. If the
larger value \(a\) has multiplicity two and the smaller is \(b<a\), the
log-product multiplier is \(\mu=ab\log(a/b)/(a-b)<a\) (by \(\log u<u-1\)), and the
constrained second variation of \(H-\mu\log\prod\) along the tangent splitting the
two large coordinates has coefficient \(-1/a+\mu/a^2<0\); this is not a local
minimum. The remaining configuration is \((x,\frac{1-x}2,\frac{1-x}2)\) with
\(x\ge1/3\), unique for a given product because \(b_3\) is a bijection. The
zero-product case is trivial.

\emph{Mixing step.} We have \(S(\rho)=H(m)+\sum_jm_jH(p_j)\). Convexity of
\(f_3\) is not available. Let \(F(u)=f_3(u/3)\) on \([0,1]\). By~\eqref{eq:f3prime}
with \(r=R^3=2x/(1-x)\ge1\), \(F'(u)=r^{2/3}\log r/(r-1)\). This is at most
\(4/3\): with \(t=r^{1/3}\ge1\), the function \(\frac43(t-t^{-2})-3\log t\) vanishes
at \(t=1\) and has derivative \((4t^3-9t^2+8)/(3t^3)>0\), since the numerator has
minimum \(5/4\) on \([1,\infty)\), at \(t=3/2\). Put
\(u_j=3(\prod p_j)^{1/3}\in[0,1]\) (AM--GM) and \(\bar u=\sum_jm_ju_j\). Since \(F\)
is increasing and \(\frac43\)-Lipschitz,
\(F(\bar u)-\sum_jm_jF(u_j)\le\frac43\sum_jm_j|u_j-\bar u|\). The mean absolute
deviation is convex in \((u_j)\), so its maximum over \([0,1]^{\dim R}\) is attained
at a \(0/1\) vector, the indicator of some set \(T\), where it equals
\(2m(T)(1-m(T))\). Finally
\(H(m)\ge h(m(T))\ge4\log2\,m(T)(1-m(T))\ge\frac83m(T)(1-m(T))\), using
\(\log2>2/3\) and the expansion of \(\log2-h(\frac{1+z}2)\) in even powers of \(z\).
Hence
\[
 S(\rho)\ge H(m)+\sum_jm_jF(u_j)\ge F(\bar u)=f_3\Bigl(\sum_jm_j\Bigl(\prod
 p_j\Bigr)^{1/3}\Bigr)\ge f_3(G_Q(\rho)).\qedhere
\]
\end{proof}

\begin{theorem}[One retained qutrit]\label{thm:qutrit}
Let \(\rho\) be a positive definite state on \(Q\otimes(\C^2)^{\otimes k}\otimes R\),
with \(R\) of any finite dimension. Let \(\tau_i\) be qubit states with largest
eigenvalues \(p_i\in[1/2,1)\), and let \(G_i(\rho)=\Tr\exp(\cE_i\log\rho)\) as in
Section~\ref{sec:entropy}. Then
\[
 S(\rho)\ge f_3\bigl(G_Q(\rho)\bigr)+\sum_{i=1}^kf_{p_i}\bigl(G_i(\rho)\bigr).
\]
\end{theorem}

\begin{proof}
Induction on \(k\); the case \(k=0\) is Proposition~\ref{prop:qutritref}. Fix a
qubit \(i\) and let \(r\) be the Bloch vector of its marginal. The unbiased axes
\(n\) (unit vectors orthogonal to \(r\)) form \(S^2\) if \(r=0\) and a great circle
otherwise; in either case a connected set invariant under \(n\mapsto-n\).
Measuring the Pauli operator \(U_n=n\cdot\vec\sigma\) on site \(i\) gives outcomes
\(\pm\) with probability \(1/2\) each and positive definite conditional states
\(\sigma_\pm(n)\), depending continuously on \(n\), with
\(\sigma_\pm(-n)=\sigma_\mp(n)\).

\emph{Equalization.} The continuous function
\(D(n)=G_Q(\sigma_+(n))-G_Q(\sigma_-(n))\) is odd. Along a path in the unbiased set
from \(n\) to \(-n\) it changes sign (or vanishes at \(n\)), so by the intermediate
value theorem there is an unbiased axis with \(G_Q(\sigma_+)=G_Q(\sigma_-)=:\bar g\).
Fix it and write \(\sigma_\pm\), \(U=U_n\).

\emph{Removed qubit.} With \(\Delta=S(\rho)-\frac12\sum_\pm S(\sigma_\pm)\), the
argument in the proof of Theorem~\ref{thm:entropy} gives
\(\Delta\ge f_{p_i}(G_i(\rho))\). That argument works for any Pauli axis
orthogonal to the Bloch vector of \(\rho_i\) and never uses the nature of the other
sites, so the qutrit and \(R\) are allowed.

\emph{Retained sites.} For every retained site \(j\) (qubit or \(Q\)), pinching site
\(i\) maps the family \(\{\tau_j\otimes\omega\}\) (respectively
\(\{\frac{\one}3\otimes\omega\}\)) into itself. Data processing, the variational
formula and the block structure of \(\frac12(\rho+U\rho U)\) give, exactly as in
Theorem~\ref{thm:entropy},
\[
 G_j(\rho)\le\tfrac12\bigl(G_j(\sigma_+)+G_j(\sigma_-)\bigr),\qquad
 G_Q(\rho)\le\tfrac12\bigl(G_Q(\sigma_+)+G_Q(\sigma_-)\bigr)=\bar g .
\]
For retained qubits, monotonicity and convexity of \(f_{p_j}\) give
\(f_{p_j}(G_j(\rho))\le\frac12\sum_\pm f_{p_j}(G_j(\sigma_\pm))\). For \(Q\),
monotonicity alone gives \(f_3(G_Q(\rho))\le f_3(\bar g)=\frac12\sum_\pm
f_3(G_Q(\sigma_\pm))\), because the two conditional values coincide.
Applying the induction hypothesis to \(\sigma_\pm\),
\[
 S(\rho)=\Delta+\tfrac12\sum_\pm S(\sigma_\pm)
 \ge f_{p_i}(G_i(\rho))+f_3(G_Q(\rho))+\sum_{j\ne i}f_{p_j}(G_j(\rho)).\qedhere
\]
\end{proof}

\begin{remark}
This odd-function argument guarantees equality for one scalar only; it does not
supply simultaneous equalization for two or more retained qutrits. Section~\ref{sec:fails} shows that the
equalization cannot be dropped: for a fixed unbiased axis the corresponding local
step fails, even with the exact Gibbs quantity \(G_Q(\rho)\). It also shows that
there is no unbiased qutrit-removal step of the qubit form.
\end{remark}

\section{Near-additivity for one \texorpdfstring{\(M_4\)}{M4} with biased qubit platypus channels}\label{sec:nearadd}

The theorem bounds the extra coherent information available to a joint
input, measured relative to the best product input. The same constant
applies no matter how many qubit-environment channels are present.

\begin{theorem}[One unrestricted \(M_4\) and any biased qubit platypus channels]\label{thm:nearadd}
For all \(n\ge0\) and \(p_1,\dots,p_n\in[1/2,1]\),
\[
 \log C_3+\sum_{i=1}^n\log C(p_i)\;\le\;
 Q^{(1)}\Bigl(M_4\otimes\bigotimes_{i=1}^n\cN_{p_i}\Bigr)\;\le\;
 \log C_3+\sum_{i=1}^n\log C(p_i)+\mathsf E,
\]
where \(\mathsf E\) is the universal constant~\eqref{eq:epsdef}, independent of
\(n\) and of the biases, and
\[
 0\le\mathsf E<\log(2)/500,\qquad \mathsf E/\log2<0.002\text{ bits (Lean-verified)}.
\]
The maximum is taken over all complex density operators on the joint
input. A product input attains the lower endpoint. In particular,
the excess over the sum of one-use maxima is strictly less than
\(0.002\) bits.
\end{theorem}

\noindent The exact rational certificate checked in Lean also gives
\(\mathsf E<\log(2)/500\). Thus the one-shot excess is strictly below
\(0.002\) bits. This controls the same integral~\eqref{eq:epsdef}.

\begin{remark}[Scope]\label{rem:nearadd-scope}
The two-factor mixed product (\(n=1\)) is exactly additive by
the distinct-reset specialization of Alhejji's
argument~\cite[Theorem~1.3 and Proposition~4.4]{Alhejji25}. For \(n=2\),
Theorem~\ref{thm:threeuse} gives an exact bound on two restricted classes
of inputs. Theorem~\ref{thm:nearadd} bounds the unrestricted optimum;
it does not show that the excess is positive. Regularizing the mixed product
would introduce multiple copies of \(M_4\), outside the theorem's
hypotheses. No capacity formula for \(M_4\) follows.
\end{remark}

\paragraph{The defect.}
The qubit interpolation already controls every qubit term without loss.
At the single qutrit, the loss at time \(t\) is the largest scalar
remainder over the possible qutrit Gibbs parameters. Integrating that
remainder gives \(\mathsf E\). Here are the coefficients used to define it.

For \(0\le t<1\) put \(r=1-t\), \(a=2\log R_0\), \(y=a/(2r)\) and
\[
 Z=e^{2y}+2e^{-y},\quad L=Z^r,\quad x=\frac{e^{3y}}{e^{3y}+2},\quad g=\frac1Z=b_3(x),
\]
\[
 w=L\,\frac{3(x-x_0)}{3x_0-1},\quad \Phi=L+w=L\,\frac{3x-1}{3x_0-1},\quad
 c=(\log\Phi)',\quad K=w'-cw,
\]
with primes denoting \(d/dt\) (except on \(f_3\)). Here \(Z=\Tr\exp(H_0/r)\) for the
calibrating Hamiltonian \(H_0=\mathrm{diag}(a,-a/2,-a/2)\), whose Gibbs state has
spectrum \((x,\frac{1-x}2,\frac{1-x}2)\). Define
\begin{equation}\label{eq:epsdef}
 \varepsilon(t)=\max_{0\le u\le1/3}\bigl[Ku^r-f_3(u)-c\bigr],\qquad
 \mathsf E=\int_0^1\varepsilon(t)\,dt .
\end{equation}

\subsection{The qutrit schedule}

\begin{lemma}\label{lem:qutritcoeff}
\begin{enumerate}[label=(\roman*)]
\item \(x\ge x_0\), \(w\ge0\), \(w(0)=0\), \(\Phi(0)=Z(0)\). As \(t\uparrow1\):
\(L\to e^a\), \(w\to3\) and \(\Phi\to e^a+3\), so
\(\lim_{t\uparrow1}\Phi(t)/\Phi(0)=C_3\).
\item \((\log L)'=-f_3(g)\), \(K=f_3'(g)g^{1-r}/r\) and \(c=Kg^r-f_3(g)\).
\item \(\varepsilon\ge0\), and \(Ku^r-f_3(u)\le c+\varepsilon(t)\) for all
\(u\in[0,1/3]\). The function \(\varepsilon\) is continuous on \([0,1)\) and tends to
\(0\) as \(t\uparrow1\), so \(\mathsf E\) is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) \(y\ge a/2\) and \(x\) increases with \(y\), so \(x\ge x_0\); note \(x(0)=x_0\)
because \(e^{a}=R_0^2\) gives \(e^{3a/2}=R_0^3=2x_0/(1-x_0)\). As \(r\downarrow0\),
\(Z^r\to e^a\) and \(x\to1\), so \(w\to3e^a(1-x_0)/(3x_0-1)\). Stationarity of
\(x+3b_3(x)\), \(b_3(x_0)(3x_0-1)=x_0(1-x_0)\), with \(x_0=e^a/Z(0)\) and
\(b_3(x_0)=1/Z(0)\), gives \(e^a(1-x_0)=3x_0-1\), so \(w\to3\). Then
\(\Phi(1^-)/\Phi(0)=(e^a+3)/Z(0)=x_0+3b_3(x_0)=C_3\).
(ii) \(\frac d{dt}[r\log\Tr e^{H_0/r}]\) is minus the entropy of the Gibbs state,
which is \(f_3(g)\). Next \(dx/dy=3x(1-x)\) and \(y'=y/r\), so
\((\log(3x-1))'=9yx(1-x)/(r(3x-1))\). A direct computation with
\(x=e^{3y}/(e^{3y}+2)\) and~\eqref{eq:f3prime} gives
\(9yx(1-x)/(3x-1)=f_3'(g)g\). Hence \(c=-f_3(g)+f_3'(g)g/r\). As in
Lemma~\ref{lem:coeff}, \(K=w'-cw=-L'+cL=L(c+f_3(g))=Lf_3'(g)g/r=f_3'(g)g^{1-r}/r\),
using \(g^r=1/L\). Then \(Kg^r=f_3'(g)g/r=c+f_3(g)\).
(iii) Take \(u=g\) for \(\varepsilon\ge0\). As \(r\downarrow0\), \(y\to\infty\),
\(g=O(e^{-2y})\), \(f_3(g)=O(ye^{-3y})\) and \(f_3'(g)=O(ye^{-y})\), so
\(K\to0\) and \(c\to0\); hence \(0\le\varepsilon\le K3^{-r}+|c|\to0\). Continuity on
\([0,1)\) follows from continuity of the coefficients and compactness of
\([0,1/3]\).
\end{proof}

For qubit sites, Lemma~\ref{lem:coeff}(iii) is the analogue of (iii) with
\(\varepsilon\equiv0\); there it follows from convexity of \(f_p\). For the
qutrit, \(\varepsilon\) cannot vanish identically, by
Proposition~\ref{prop:scalarnogo} below.

\subsection{Proof of Theorem~\ref{thm:nearadd}}

\emph{Lower bound.} The product of the input of Lemma~\ref{lem:m4one} and the
inputs of Proposition~\ref{prop:attain} (or the noiseless inputs for
\(p_i=1\)) gives \(\log C_3+\sum_i\log C(p_i)\), since coherent information is
additive on product inputs to product channels.

\emph{Upper bound.} First let all \(p_i<1\). By pinching, \eqref{eq:osector} and
the Gibbs dual exactly as in the proof of the upper bound in
Theorem~\ref{thm:main} (Section~\ref{sec:reduction}), it suffices to prove that
for every Hermitian \(H\) on \(\C^3\otimes(\C^2)^{\otimes n}\)
\begin{equation}\label{eq:relaxed}
 \sum_{S}\Bigl(\prod_{i\notin S}d_i\Bigr)e^{\lmax(H_S)}\le
 e^{\mathsf E}\,C_3\prod_{i=1}^nC_i\;\Tr e^H ,
\end{equation}
where \(S\) ranges over subsets of \(\{Q,1,\dots,n\}\), \(H_S\) is the partial
expectation over the sites not in \(S\) (with \(\cE_Q\) at the qutrit),
\(d_Q=3\), and \(d_i=e^{h(p_i)}\), \(C_i=C(p_i)\) at the qubits.

Run the interpolation of Section~\ref{sec:interp} with the qutrit coefficients
\(w_Q,c_Q,K_Q,\Phi_Q\) of Lemma~\ref{lem:qutritcoeff} and the qubit coefficients
of Lemma~\ref{lem:coeff}, all at a common time \(t\). Lemma~\ref{lem:flow} holds
at the qutrit, with \(G_Q\) in place of \(G_i\), by the same computation. The
derivative computation in the proof of Theorem~\ref{thm:tensor} gives
\[
 \Bigl(\sum_ic_i\Bigr)F-F'=\sum_SW_ST_S\Bigl[S(\rho_S)+\sum_{i\in S}\bigl(c_i-K_iG_i(\rho_S)^r\bigr)\Bigr],
\]
the sum over \(i\) including \(Q\) when \(Q\in S\). If \(Q\notin S\), the bracket
is nonnegative as in Part~I. If \(Q\in S\), Lemma~\ref{lem:qutritcoeff}(iii) with
\(u=G_Q(\rho_S)\le1/3\), Lemma~\ref{lem:coeff}(iii) at the qubits and
Theorem~\ref{thm:qutrit} (with trivial \(R\)) applied to \(\rho_S\) give
\[
 S(\rho_S)+\sum_{i\in S}\bigl(c_i-K_iG_i(\rho_S)^r\bigr)\ge
 S(\rho_S)-f_3(G_Q(\rho_S))-\sum_{i\in S\setminus\{Q\}}f_{p_i}(G_i(\rho_S))-\varepsilon(t)\ge-\varepsilon(t).
\]
Since \(W_ST_S\ge0\), \((\sum_ic_i)F-F'\ge-\varepsilon(t)F\), so
\(\frac d{dt}\log\bigl(F/\prod_i\Phi_i\bigr)\le\varepsilon(t)\) on \([0,1)\).
Integrating, and using the endpoint values as in Part~I together with
Lemma~\ref{lem:qutritcoeff}(i), gives~\eqref{eq:relaxed}. Pure qubit resets
\(p_i=1\) follow by the continuity argument used for Theorem~\ref{thm:main}.
Proposition~\ref{prop:Ecert} below gives the numerical bound on \(\mathsf E\).
\qed

\subsection{The interval certificate}

\begin{proposition}\label{prop:Ecert}
\(\mathsf E<0.001561\) nats, hence \(\mathsf E/\log2<0.00226\) bits.
\end{proposition}

\begin{proof}
\emph{Reparametrization.} Parametrize \(u=b_3(x)\in[0,1/3]\) by
\(\eta=\log R\in[0,\infty)\), so that
\(\ell(\eta):=\log u=-2\eta-\log(1+2e^{-3\eta})\) and
\(f_3(u)=\log(1+2e^{-3\eta})+6\eta/(e^{3\eta}+2)\). The calibrated point is
\(\eta_0=y=\log R_0/r\); we write \(f_3(\eta)\) for \(f_3(u(\eta))\). The objective in~\eqref{eq:epsdef} is
\[
 \mathcal F(t,\eta)=K\bigl(e^{r\ell(\eta)}-e^{r\ell(\eta_0)}\bigr)+f_3(\eta_0)-f_3(\eta),
\]
using \(c=Kg^r-f_3(g)\). In its \(t\)-derivative the implicit \(\eta_0\) terms cancel
by calibration, leaving
\(\mathcal F_t=K'(e^{r\ell}-e^{r\ell_0})+K(\ell_0e^{r\ell_0}-\ell e^{r\ell})\) with
\(\ell_0=\ell(\eta_0)\) and \(K'/K=\ell_0+D_r(\eta_0)\eta_0/r+1/r\), where
\[
 D_r(\eta)=3-r+\frac1\eta-\frac{3e^{3\eta}}{e^{3\eta}-1}-\frac{3(1-r)e^{3\eta}}{e^{3\eta}+2}
\]
is \(\frac{d}{d\eta}\log H_r\) for \(H_r(u)=f_3'(u)u^{1-r}\). The
\(\eta\)-derivative, after removing the singularity at \(0\), is
\(\mathcal F_\eta=Kre^{r\ell}\bigl(1-\frac{3e^{3\eta}}{e^{3\eta}+2}\bigr)+
\frac{18\eta e^{3\eta}}{(e^{3\eta}+2)^2}\); its sign is that of
\(H_r(u(\eta))-H_r(g)\).

\emph{Shape of \(H_r\).} The function \(\eta\mapsto D_r(\eta)\) is decreasing:
the derivative of \(1/\eta-3e^{3\eta}/(e^{3\eta}-1)\) is
\(-1/\eta^2+9/(4\sinh^2(3\eta/2))<0\) and the last term is nonincreasing. Also
\(D_r(0^+)=1/2\) and \(D_r(\infty)=-(3-2r)<0\). Hence \(H_r\) is unimodal in
\(\eta\), and so is \(f_3'(u(\eta))\) (the case \(r=1\) of the same computation
without the last term).

\emph{Tail \(t\ge3/4\).} Then \(r\le1/4\), \(\eta_0=\log R_0/r\ge1.52\) and
\(e^{3\eta_0}>10\), so \(D_r(\eta_0)<-1\) and \(\eta_0\) lies on the decreasing
branch of \(H_r\). By the sign rule for \(\mathcal F_\eta\), the only interior local
maximum of \(\mathcal F(t,\cdot)\) is \(\eta_0\), where \(\mathcal F=0\), and the
other candidate is the endpoint \(\eta=0\) (\(u=1/3\)), where
\(\mathcal F=K3^{-r}-\log3-c\). Here \(c>0\): \(gf_3'(g)\ge9\eta_0/(e^{3\eta_0}+2)\),
\(f_3(g)\le2e^{-3\eta_0}+6\eta_0/(e^{3\eta_0}+2)\), and
\(c=gf_3'(g)/r-f_3(g)\) with \(r\le1/4\). Moreover \(K3^{-r}\) is decreasing on
the tail, since \(\frac{d}{dt}\log(K3^{-r})=(r(\ell_0+\log3)+\eta_0D_r(\eta_0)+1)/r<0\)
(\(\ell_0<-\log3\), \(\eta_0D_r<-1\)), and an interval evaluation at \(t=3/4\) gives
\(K3^{-r}<\log3\). So \(\varepsilon=0\) for \(t\ge3/4\).

\emph{Domain reduction for \(t\le3/4\).} Then \(\eta_0\in[\log R_0,4\log
R_0]\subset[0.38,1.54]\). By unimodality, \(f_3'(u(\eta))\) on that interval is at
least its value at an endpoint, and an interval check shows that both exceed
\(f_3'(u(2))\). Since \(u\) decreases in \(\eta\), \(H_r(u(2))<H_r(g)\); as
\(D_r(\eta)<0\) for \(\eta\ge2\) and \(r\in[1/4,1]\) (indeed \(D_r(2)\) increases with \(r\), and \(D_1(2)\approx-0.507\)), \(H_r(u(\eta))<H_r(g)\) for all \(\eta\ge2\), so
\(\mathcal F(t,\cdot)\) is decreasing on \([2,\infty)\). Thus
\(\varepsilon(t)=\max_{0\le\eta\le2}\max(\mathcal F(t,\eta),0)\).

\emph{Interval computation.} The script \texttt{check\_m4\_mixed\_capacity\_defect.py}
splits \([0,3/4]\) into 192 cells of width \(2^{-8}\) and \([0,2]\) into dyadic
ribbons, bisected to depth 9. On each box it encloses \(\mathcal F\),
\(\mathcal F_t\) and \(\mathcal F_\eta\) in interval arithmetic. If
\(\mathcal F_\eta\) has a fixed sign on the box, it evaluates the relevant
\(\eta\)-endpoint at the cell midpoint and adds \(\frac{\Delta t}2\sup|\mathcal F_t|\);
otherwise, at full depth, it evaluates the box midpoint and adds the two Lipschitz
terms. The supremum over ribbons bounds \(\sup_{\text{cell}}\varepsilon\), and the
upper Riemann sum is accumulated with interval addition. The grid points are exact
binary rationals. The result is the enclosure
\([0.0015604111482316507720514395987390122,\ 0.0015604111482316507720514395987719456]\)
of the computed upper sum, so \(\mathsf E\le0.0015604112<0.001561\) nats. The
script asserts this bound and the bound in bits.
\end{proof}

\begin{remark}
The certificate relies on the written analytic facts above for the tail and the
domain reduction; the script asserts the numerical inputs \(R_0\) bracket,
\(\eta_0\in[0.38,1.54]\), \(f_3'(u(2))<\min f_3'(u(\{0.38,1.54\}))\) and
\(K3^{-r}<\log3\) at \(t=3/4\), but not the inequality \(D_r(2)<0\) or the
monotonicity of \(D_r\), which are proved by hand. It is reproducible
directed-interval arithmetic, not a formal proof.
\end{remark}

\section{Exact additivity for plane-restricted generalized platypus channels}\label{sec:plane}

\noindent\textbf{Status.} Written proof of a reduction to Theorem~\ref{thm:tensor}
of Part~I. The Lean development checks that inequality for all positive weights
\(d_i\), for diagonal resets (statement
\texttt{heterogeneous\_\allowbreak weighted\_\allowbreak matrix\_\allowbreak tensor\_\allowbreak bound}); general qubit resets follow by local
unitary conjugation. The physical restricted-input maximum and the flat-reset \(M_4\)
specialization have scoped private Lean~4.35.0 replays. The identity
with unrestricted singleton values for general nonflat resets remains
a written argument. Novelty unverified.

\medskip
Let \(\tau\) be a reset on \(\C^k\) and \(P\) an orthogonal projector of rank two
that commutes with \(\tau\) and whose range contains a top eigenvector of \(\tau\).
Put \(\lambda=\Tr P\tau\in(0,1]\), the qubit state
\(\tau_P=P\tau P/\lambda\) on \(\mathrm{ran}\,P\cong\C^2\) with top eigenvalue
\(\beta\in[1/2,1]\), and, if \(\lambda<1\),
\(\tau_{P^\perp}=(\one-P)\tau(\one-P)/(1-\lambda)\). The \emph{plane-restricted}
channel \(\mathcal O_\tau|_P\) is \(\mathcal O_\tau\) with input restricted to
\(\C\ket0\oplus\mathrm{ran}P\), the active vectors being those transported into
\(\mathrm{ran}P\). Qubit platypus channels are the case \(k=2\), \(P=\one\),
\(\lambda=1\). For \(M_4\), any fixed plane \(P\subset\C^3\) qualifies, with
\(\lambda=2/3\), \(\tau_P=\one/2\), \(\beta=1/2\); the restricted channel still has a
three-dimensional environment, since inactive inputs populate \(P^\perp\). Define
\[
 J(\alpha)=h(\alpha)+\alpha S(\tau_P)-h\bigl(1-(1-\beta)\alpha\bigr),\qquad0\le\alpha\le1.
\]

\begin{theorem}\label{thm:plane}
For any finite family of plane-restricted channels \(\mathcal O_{\tau_i}|_{P_i}\),
with possibly different ambient dimensions, resets and planes,
\[
 Q^{(1)}\Bigl(\bigotimes_i\mathcal O_{\tau_i}|_{P_i}\Bigr)=\sum_iQ^{(1)}\bigl(\mathcal O_{\tau_i}|_{P_i}\bigr)
 =\sum_iQ^{(1)}(\mathcal O_{\tau_i}).
\]
In particular, for any fixed planes \(P_1,\dots,P_m\subset\C^3\) and
\(p_1,\dots,p_n\in[1/2,1]\),
\(Q^{(1)}\bigl(\bigotimes_kM_4|_{P_k}\otimes\bigotimes_i\cN_{p_i}\bigr)=m\log C_3+\sum_i\log C(p_i)\).
\end{theorem}

The planes are fixed in advance; they may not be chosen adaptively or
conditionally on other sectors. The theorem does not cover unrestricted \(M_4\).
For two factors, the statement is covered by Alhejji's two-letter
theorem~\cite[Theorem~1.3 and Section~4.3]{Alhejji25}, which applies even to
unrestricted channels; the content here is the extension to arbitrarily many
factors.

\begin{proof}
\emph{Single site.} For an unrestricted site, the inactive/active pinching and
concavity reduce \(Q^{(1)}(\mathcal O_\tau)\) to inputs with a pure active state
\(\psi\). By Ky Fan's maximum principle, the spectrum of
\(p\tau+(1-p)\psi\) is majorized by \(p\lambda^\downarrow+(1-p)e_1\), which is the
spectrum when \(\psi\) is a top eigenvector of \(\tau\). So the aligned input is
optimal~\cite[Section~4]{LLSSS23}, and it is available in
\(\mathcal O_\tau|_P\), giving the second equality. For the aligned input with
inactivity \(p\), the environment is block diagonal for \(P\oplus P^\perp\), with
inside mass \(z=1-(1-\lambda)p\), inside state \(\alpha\tau_P+(1-\alpha)\psi\) with
\(\alpha=\lambda p/z\), and outside block \((1-\lambda)p\,\tau_{P^\perp}\). Using
\(S(\tau)=h(\lambda)+\lambda S(\tau_P)+(1-\lambda)S(\tau_{P^\perp})\) and the chain
rule \(h(p)+ph(\lambda)=h(z)+zh(\alpha)\), the coherent information is exactly
\(zJ(\alpha)\).

\emph{Flag decomposition.} Pinch every site and let \(A\) be the random set of
active sites, with law \(m\), and \(\omega_A\) the active sector states (which may be
entangled across \(A\)). Decompose each inactive reset as
\(\lambda_i\tau_{P_i}\oplus(1-\lambda_i)\tau_{P_i^\perp}\). The environment is
block diagonal in the flag string \(Y\in\{\mathrm{in},\mathrm{out}\}^n\); given
\(A\), \(Y_i=\mathrm{in}\) for \(i\in A\) and, independently for \(i\notin A\),
\(Y_i=\mathrm{in}\) with probability \(\lambda_i\). Given \(Y=y\), outside sites are
inactive with environment \(\tau_{P_i^\perp}\), and the inside sites carry a qubit
sector mixture \(E_{\mathrm{in}}^{(y)}=\sum_{A}m(A\mid y)\,\omega_A\otimes
\bigotimes_{i\in\mathrm{in}(y)\setminus A}\tau_{P_i}\). Expanding \(S(\tau_i)\) in
the receiver entropy \(H(A)+\sum_i\Pr(i\notin A)S(\tau_i)\), the terms
\(\sum_i\Pr(i\notin A)h(\lambda_i)=H(Y\mid A)\) and \(H(A)+H(Y\mid A)-H(Y)=H(A\mid Y)\)
give the exact identity
\[
 I_c=\sum_y\Pr(y)\Bigl[H(A\mid y)+\sum_{i\in\mathrm{in}(y)}\Pr(i\notin A\mid y)S(\tau_{P_i})
 -S\bigl(E^{(y)}_{\mathrm{in}}\bigr)\Bigr],
\]
because the outside contributions \(S(\tau_{P_i^\perp})\) cancel between receiver
and environment. This is an entropy identity after pinching; the receiver is not
given the flag.

\emph{Weighted bound.} For a qubit sector mixture with resets of top eigenvalues
\(\beta_i<1\), inactivity marginals \(\alpha_i\) and any weights \(d_i>0\), the Gibbs
argument of Section~\ref{sec:reduction} with Theorem~\ref{thm:tensor} (valid for
every \(d_i>0\)) gives, for arbitrary correlated sector laws,
\(H(A)+\sum_i\alpha_i\log d_i-S(E)\le\sum_i\log C_{\beta_i}(d_i)\), where
\(C_\beta(d)=\max_{1/2\le u\le1}\{u+d\,b_\beta(u)\}\). Adding
\(\sum_i\alpha_i[S(\tau_{P_i})-\log d_i]\), the bracket for \(y\) is at most
\(\sum_{i\in\mathrm{in}(y)}[\log C_{\beta_i}(d_i)+\alpha_i(S(\tau_{P_i})-\log d_i)]\)
with \(\alpha_i=\Pr(i\notin A\mid y)\). For \(\alpha_i\in(0,1)\) choose
\(x_i=1-\alpha_i(1-\beta_i)\ge\beta_i\) and
\(d_i=x_i\alpha_i/((1-\alpha_i)b_{\beta_i}(x_i))\). Since
\(b_\beta'(x)/b_\beta(x)=(\beta-x)/(x(1-x))=-(1-\alpha)/(x\alpha)\), \(x_i\) is the
stationary point, hence the maximizer by concavity of \(b_\beta\), and
\(x_i/(x_i+d_ib_{\beta_i}(x_i))=1-\alpha_i\). Substituting,
\(\log C_{\beta_i}(d_i)+\alpha_i(S(\tau_{P_i})-\log d_i)=J_i(\alpha_i)\). The cases
\(\alpha_i\in\{0,1\}\) follow by letting \(d_i\to0\) or \(\infty\) (both give
\(J_i=0\)), and \(\beta_i=1\) by continuity in the reset.
Hence \(I_c\le\sum_y\Pr(y)\sum_{i\in\mathrm{in}(y)}J_i(\Pr(i\notin A\mid y))\).

\emph{Concavity and Jensen.} With \(x=1-(1-\beta)\alpha\),
\(J''(\alpha)=-\frac1{\alpha(1-\alpha)}+\frac{1-\beta}{\alpha x}\le0\), since
\(x-(1-\beta)(1-\alpha)=\beta\ge0\). Averaging over \(y\) with \(y_i=\mathrm{in}\),
Jensen's inequality gives
\(I_c\le\sum_i\Pr(Y_i=\mathrm{in})\,J_i\bigl(\Pr(i\notin A\mid Y_i=\mathrm{in})\bigr)\).
With \(p_i=\Pr(i\notin A)\) we have \(\Pr(Y_i=\mathrm{in})=1-(1-\lambda_i)p_i\) and
\(\Pr(i\notin A\mid Y_i=\mathrm{in})=\lambda_ip_i/(1-(1-\lambda_i)p_i)\), so each term
is the single-site coherent information at inactivity \(p_i\) with aligned active
input. Therefore \(I_c\le\sum_iQ^{(1)}(\mathcal O_{\tau_i}|_{P_i})\), and product
inputs attain equality. For \(M_4|_P\) the single-site value is \(\log C_3\) by
Lemma~\ref{lem:m4one}, since the optimal input of that lemma is available in every
plane.
\end{proof}

\section{Three uses: one \texorpdfstring{\(M_4\)}{M4} with two qubit platypus channels, real inputs}\label{sec:threeuse}

\noindent\textbf{Status.} Written proof, restricted to real inputs (and to
complex inputs without fully active weight). It reduces to
Theorem~\ref{thm:plane}. Not Lean-verified. Novelty unverified. Unrestricted
complex inputs remain open (Section~\ref{sec:fails}). Two-use statements are
covered by Alhejji~\cite[Theorem~1.3 and Section~4.3]{Alhejji25} and are not
claimed here.

\medskip
Call an input of \(M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\) \emph{real} if its
density matrix has real entries in the computational bases of
Definitions~\ref{def:channel} and~\ref{def:ochannel}.

\begin{theorem}\label{thm:threeuse}
Let \(p_A,p_B\in[1/2,1]\) and \(\cN=M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\).
\begin{enumerate}[label=(\roman*)]
\item For every real input \(\rho\),
\(I_c(\rho,\cN)\le\log C_3+\log C(p_A)+\log C(p_B)\), with equality for real product
inputs.
\item The same bound holds for every complex input whose pinched sector law gives
zero weight to the fully active sector \(\{Q,A,B\}\).
\end{enumerate}
\end{theorem}

The proof uses only that the distinguished site has a flat reset, so the same
holds with \(M_4\) replaced by \(M_{d+1}\) (flat reset on \(\C^d\)) for any
\(d\ge2\).

\subsection{A concavity principle for frame deformations}

Pinch the input and decompose each sector state into pure states. At fixed sector
masses the receiver entropy is fixed by~\eqref{eq:osector} and the environment
entropy is concave in each sector state, so it suffices to treat pure active
states \(\psi_S\), \(S\subseteq\{Q,A,B\}\); for a real input they can be taken
real, since real density matrices have real eigenvectors. Write
\(E_Q=\C^3\) and \(R=E_A\otimes E_B\). The sectors with \(Q\notin S\) contribute
\(\one_{E_Q}\otimes B_0\) with \(B_0\ge0\) on \(R\): this is where flatness of the
\(M_4\) reset is used. For each proper sector \(j\in\{Q,QA,QB\}\) take a Schmidt
decomposition of \(\psi_j\) across \(E_Q\) versus the rest, with isometric frame
\(V_j:\C^{r_j}\to E_Q\), \(r_j\le1,2,2\) respectively, and absorb the mass, the
Schmidt coefficients and vectors, and a square root of the inactive resets into a
fixed map \(W_j\) such that the sector contributes
\((V_j\otimes\one)W_jW_j^*(V_j^*\otimes\one)\). Treat the fully active sector \(F\)
in the same way, with frame \(V_F\) spanning \(\mathrm{supp}\,\rho_{F,Q}\), where
\(\rho_{F,Q}\) is the \(Q\)-marginal of \(\psi_F\), and a one-column \(W_F\) carrying
\(\sqrt{m_F}\,\psi_F\).

\begin{lemma}\label{lem:gramconcave}
Let \(V_j:\C^{r_j}\to E'\) be arbitrary linear maps into a Hilbert space \(E'\),
\(W_j\) fixed, \(B_0\ge0\), and
\(X=\one_{E'}\otimes B_0+\sum_j(V_j\otimes\one)W_jW_j^*(V_j^*\otimes\one)\). Then
for \(t>0\)
\[
 \det(\one+tX)=\det(\one+t\,\one_{E'}\otimes B_0)\,\det\bigl(\one+tG_t\bigr),\qquad
 (G_t)_{ij}=W_i^*\bigl[(V_i^*V_j)\otimes(\one+tB_0)^{-1}\bigr]W_j .
\]
Consequently, along any affine family of Gram matrices \(K=[V_i^*V_j]\) on which
\(\Tr X\) is constant, \(-\Tr X\log X\) is concave in \(K\).
\end{lemma}

\begin{proof}
The determinant identity is Sylvester's identity applied to
\(A+t\mathcal V\mathcal W\mathcal W^*\mathcal V^*\) with
\(A=\one+t\,\one\otimes B_0\), \(\mathcal V=[V_j\otimes\one]_j\) and
\(\mathcal W=\mathrm{diag}(W_j)\), since \(A^{-1}=\one\otimes(\one+tB_0)^{-1}\).
The matrix \(G_t\) is positive semidefinite and affine in \(K\), so
\(\log\det(\one+tX)\) is concave in \(K\). For \(x\ge0\),
\(x-x\log x=\int_0^\infty[\log(1+tx)-tx/(1+t)]\,t^{-2}\,dt\) (integration by parts),
hence
\(-\Tr X\log X=\int_0^\infty[\log\det(\one+tX)-t\Tr X/(1+t)]\,t^{-2}\,dt-\Tr X\),
which is concave when \(\Tr X\) is fixed. Zero eigenvalues are allowed.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:threeuse}}

Equality for product inputs follows from Lemma~\ref{lem:m4one} and
Proposition~\ref{prop:attain}, whose optimal inputs are real. For the upper bound
it suffices to show that the configuration can be replaced, without changing the
masses or increasing the environment entropy, by one in which all the
\(Q\)-supports of active sectors lie in a common plane \(P\subset E_Q\). Such a
configuration is an input of \(M_4|_P\otimes\cN_{p_A}\otimes\cN_{p_B}\), and
Theorem~\ref{thm:plane} bounds its coherent information by
\(\log C_3+\log C(p_A)+\log C(p_B)\).

\emph{(ii) Zero fully active weight.} Let \(\mathcal K\) be the block elliptope of
positive semidefinite block matrices with diagonal blocks \(\one_{r_j}\),
\(j\in\{Q,QA,QB\}\). Every \(K\in\mathcal K\) is realized by isometric frames in
\(E'=\C^{D}\), \(D=\max(3,\sum_jr_j)\). Since \(\one_{E'}\otimes B_0\) is unitarily
invariant, for \(K\) of rank at most \(3\) the entropy of \(X(K)\) equals that of a
physical configuration plus the constant entropy of
\(\one_{D-3}\otimes B_0\). The trace of \(X(K)\) does not depend on \(K\). By
Lemma~\ref{lem:gramconcave} the entropy is concave on \(\mathcal K\), so it is
minimized at an extreme point. If \(K\) is extreme of rank \(r\), realized by
frames spanning \(\C^r\), there is no nonzero Hermitian \(H\) on \(\C^r\) with
\(V_j^*HV_j=0\) for all \(j\): otherwise \(K\pm\varepsilon[V_i^*HV_j]=
[V_i^*(\one\pm\varepsilon H)V_j]\) are two distinct points of \(\mathcal K\) with
midpoint \(K\). The Hermitian matrices on \(\C^r\) have real dimension \(r^2\), and
the constraints number at most \(1+4+4=9\). This excludes \(r\ge4\). For \(r=3\)
with ranks \((1,2,2)\), the two planes meet in a line \(\ell\), and the condition
\(\langle v|H|v\rangle=0\) for \(v\in\ell\) is common to both plane constraints, so
at most \(4+4-1+1=8<9\) conditions are independent; smaller ranks give fewer
constraints. Hence a minimizing extreme point has rank at most \(2\), which is the
common plane.

\emph{(i) Real inputs.} Now allow \(m_F>0\). Let \(U\subseteq E_Q\) be the span of
the ranges of \(V_Q,V_{QA},V_{QB}\) and of \(\mathrm{supp}\,\rho_{F,Q}\), and
\(r=\dim U\). For a Hermitian \(H\) supported on \(U\) with
\begin{equation}\label{eq:gramconstraints}
 V_j^*HV_j=0\quad(j\in\{Q,QA,QB\}),\qquad \Tr(H\rho_{F,Q})=0,
\end{equation}
deform \(V_j\mapsto(\one+sH)^{1/2}V_j\) for all four sectors, for \(s\) in the
interval where \(\one+sH\ge0\). The proper frames stay isometric, \(\psi_F\) stays
normalized, the masses are unchanged, the Gram entries
\(V_i^*(\one+sH)V_j\) are affine in \(s\), and \(\Tr X\) is constant. By
Lemma~\ref{lem:gramconcave} the entropy is concave in \(s\). If \(H\ne0\) were
semidefinite, \eqref{eq:gramconstraints} would force \(H\) to vanish on every
proper range and on \(\mathrm{supp}\,\rho_{F,Q}\), hence on \(U\). So \(H\) has
both signs, the interval is compact, and at each endpoint \((\one+sH)^{1/2}\) is
singular on \(U\), so the joint span drops in dimension. One endpoint has
entropy no larger than at \(s=0\).

For real data and \(r\ge4\), take \(H\) real symmetric. These form a space of
dimension \(r(r+1)/2\ge10\), and~\eqref{eq:gramconstraints} imposes at most
\(1+3+3+1=8\) real conditions. So a nonzero \(H\) exists, and the deformed data
stay real. Iterate down to \(r\le3\). At \(r=3\) take \(H=iA\) with \(A\) real
antisymmetric, a three-dimensional space. For a real frame of rank \(2\),
\(V_j^*AV_j\) is a real antisymmetric \(2\times2\) matrix, so the condition is a
single one; for rank \(1\) it is automatic; and
\(\Tr(iA\rho_{F,Q})=0\) automatically because \(\rho_{F,Q}\) is real symmetric. At
most two conditions remain, so a nonzero \(H\) exists, and one deformation
reaches \(r\le2\). The data may become complex there, but no further step is needed.
\qed

\begin{remark}
For complex data the same deformation reduces \(r\ge4\) to \(r=3\), since
\(r^2\ge16>4+4+1+1\). At \(r=3\) with two distinct pair planes, the proper
constraints can leave a one-dimensional real kernel, which the normalization
condition \(\Tr(H\rho_{F,Q})=0\) can remove. Proposition~\ref{prop:ninth} shows that
this happens, even when \(\psi_F\) is the entropy-optimal fully active direction.
This is the only gap between Theorem~\ref{thm:threeuse} and unrestricted three-use
additivity for \(M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\).
\end{remark}

\section{Universal minimum-rank alignment}\label{sec:rank}

\noindent\textbf{Status.} The full density-matrix minimum-rank statement,
including arbitrary reset support and pure attainment for any prescribed
unit support vector, has a scoped private Lean~4.35.0 replay, using only
the standard axioms. The exact modular finite replay in
Appendix~\ref{app:checks} is a separate control. Novelty unverified.

\medskip
This section concerns the order-zero (Hartley) entropy \(S_0=\log\mathrm{rank}\)
of the environment mixtures of~\eqref{eq:osector}, in arbitrary local dimensions.
It does not imply any positive-order R\'enyi comparison or channel additivity.

\begin{theorem}\label{thm:rank}
Let \(\tau_i\) be states on \(\C^{k_i}\) with ranks \(r_i\ge1\), \(i\in[n]\), and let
\(\mathcal A\) be a family of subsets of \([n]\) (the occupied active sets). For
weights \(p_A>0\) and arbitrary states \(\rho_A\) on \(\bigotimes_{i\in A}\C^{k_i}\)
put \(\Omega=\sum_{A\in\mathcal A}p_A\,\rho_A\otimes\bigotimes_{i\notin A}\tau_i\).
Then
\[
 \min\mathrm{rank}\,\Omega=R_*:=\Bigl|\bigcup_{A\in\mathcal A}\{s:\ s_i=0\ (i\in
 A),\ 0\le s_i<r_i\ (i\notin A)\}\Bigr|
 =\sum_{\substack{B\subseteq[n]\\ \exists A\in\mathcal A:\,A\cap B=\emptyset}}\ \prod_{i\in B}(r_i-1),
\]
the minimum being over all \(\rho_A\). It is attained by using one fixed unit vector
in \(\mathrm{supp}\,\tau_i\) (for instance a top eigenvector) at every active
occurrence of site \(i\). Thus \(\min S_0(\Omega)=\log R_*\), independently of the
weights.
\end{theorem}

\begin{proof}
At each site choose an orthonormal basis \(e_0,e_1,\dots\) whose first \(r_i\)
vectors span \(\mathrm{supp}\,\tau_i\), and order global coordinate strings
lexicographically. For positive weights the range of \(\Omega\) is the sum of the
ranges of its terms. The aligned choice \(\rho_A=\bigotimes_{i\in A}\proj{e_0}\) has
range spanned by the strings in the displayed union, so \(R_*\) is attained.

Conversely, replacing each \(\rho_A\) by a pure state \(\psi_A\) in its support can
only shrink the range. The range of \(\psi_A\otimes\bigotimes_{i\notin A}\tau_i\) is
spanned by the vectors \(\psi_A\otimes e_s\), \(s\) ranging over strings off \(A\)
with \(s_i<r_i\). Let \(a_A\) be the lexicographically first string at which
\(\psi_A\) has a nonzero coefficient. The leading coordinate of
\(\psi_A\otimes e_s\) is the string equal to \(a_A\) on \(A\) and to \(s\) off \(A\).
Vectors with distinct leading coordinates are linearly independent, so
\(\mathrm{rank}\,\Omega\) is at least the cardinality of the union \(\mathcal
U\) of the sets \(\{s:s|_A=a_A,\ s_i<r_i\ (i\notin A)\}\).

\emph{Compression.} Fix a site \(i\) and replace every fixed letter \(a_A(i)\)
(\(A\ni i\)) by \(0\). This does not increase \(|\mathcal U|\): conditioning on all
other coordinates, the fibre of \(\mathcal U\) at site \(i\) is a union of one common
initial segment \(\{0,\dots,r_i-1\}\) (possibly absent) and some singletons; after
the replacement it is that segment, or \(\{0\}\) if the segment is absent. Repeating
over all sites turns \(\mathcal U\) into the displayed union. Counting strings by
their nonzero support \(B\) gives the second formula: a string supported on \(B\)
with \(1\le s_i\le r_i-1\) lies in the set for \(A\) if and only if
\(A\cap B=\emptyset\).
\end{proof}

\begin{remark}
A second proof makes every leading index the all-zero string by a generic simultaneous
invertible local change of coordinates, which shows directly that the positions
of the active supports and of \(\mathrm{supp}\,\tau_i\) are irrelevant. The
argument also allows mask-dependent reset subspaces that are nested at each site,
and correlated omitted resets of full support. It does \emph{not} extend to
singular correlated resets with the natural ``average marginal top-eigenvector''
reference: with three qubits, the three singleton active sets, equal weights and
pure entangled omitted resets
\(\varphi_{ij}\propto x_j\ket{0_i1_j}-x_i\ket{1_i0_j}\), \((x_A,x_B,x_C)=(3,2,1)\),
that rule gives rank \(3\), whereas all-\(\ket0\) active states give rank \(2\),
which is optimal for that example.
\end{remark}

Majorization results for two-term tensor sums~\cite{Alhejji25} imply the order-zero
statement in the cases they cover, and a shifted-determinant inequality for all
positive shifts, as reported for the flat three-qubit triangle by
OpenRSI~\cite{OpenRSI26}, implies the corresponding rank statement. We claim no
priority for those subcases. A bounded search did not find the general statement
above; this is not a novelty certification.

\section{Entropy alignment on the balanced triangle}\label{sec:triangle}

\noindent\textbf{Status.} The full balanced-triangle entropy inequality and
its equality characterization have scoped private Lean~4.35.0 replays,
using only the standard axioms. The benchmark report~\cite{OpenRSI26}
is credited for the flat three-qubit special case; its reported
shifted-determinant argument is distinct from the moment proof below.
Novelty unverified.

\begin{theorem}\label{thm:triangle}
Let sites \(A,B,C\) have dimensions \(d_A,d_B,d_C\) (each may be a block of
physical sites) and \(D=d_A+d_B+d_C\). For arbitrary states
\(\rho_{AB},\rho_{AC},\rho_{BC}\) put
\[
 \Omega=\frac1D\bigl[\rho_{AB}\otimes\one_C+\rho_{AC}\otimes\one_B+\one_A\otimes\rho_{BC}\bigr],
\]
the sector mixture with active pairs \(AB,AC,BC\), weights
\(d_C/D,d_B/D,d_A/D\), and maximally mixed resets. Let \(\mathsf P\) be the sum
over \(X\in\{A,B,C\}\) of the overlaps \(\Tr(\rho^{(1)}_X\rho^{(2)}_X)\) of the two
one-site marginals at \(X\) of the two pair states containing \(X\). Then
\[
 S(\Omega)\ge\log D-\frac{3\log3}{D}+\frac{(2\log3-2)(3-\mathsf P)}{D}.
\]
Equality \(S(\Omega)=\log D-3\log3/D\) holds if and only if the three pair states
are products of one pure vector per site, the same at both appearances of each
site.
\end{theorem}

\begin{proof}
\emph{Pure states.} Let the pair states be pure, \(f_{AB},g_{AC},h_{BC}\), with
padded projectors \(P_1,P_2,P_3\) and \(S_0=P_1+P_2+P_3=D\,\Omega\). Write
\(S_0=VV^*\), where \(V\) concatenates the three isometries with ranges
\(\mathrm{ran}P_i\), and \(B=V^*V-\one_D\). The nonzero spectra of \(S_0\) and
\(\one_D+B\) coincide, \(0\le\one_D+B\le3\), and \(\Tr B=0\). Since
\(\Tr[(X_{AB}\otimes\one_C)(Y_{AC}\otimes\one_B)]=\Tr(X_AY_A)\), the pair overlaps
are \(p_X=\Tr P_iP_j\) for the two projectors sharing \(X\), and
\(\mathsf P=p_A+p_B+p_C\). Put \(z=\mathrm{Re}\Tr P_1P_2P_3\). Then
\(\Tr B^2=2\mathsf P\) and \(\Tr B^3=6z\).

On \(\ket f_{A_1B_1}\ket g_{A_2C_1}\ket h_{B_2C_2}\) let \(F_X\) swap the two copies
of \(X\). Then \(p_X=\langle F_X\rangle\) and \(z=\langle F_AF_BF_C\rangle\): the
cyclic trace contracts \(\bar f(i,b)g(i,c)\,\bar g(a,j)h(b,j)\,\bar h(k,c)f(a,k)\),
the ket has coordinates \((a,k;i,c;b,j)\) and the bra \((i,b;a,j;k,c)\), which is
the product of the three local transpositions. The swaps commute with
simultaneous eigenvalues \(\pm1\), and \(1-s_As_Bs_C\le\sum_X(1-s_X)\) for signs,
so \(z\ge\mathsf P-2\).

Let \(\mathsf b=(\log3-2)/4<0\). For \(0\le x\le3\),
\(x\log x\le x[(x-1)+\mathsf b(x-1)^2]\): for \(x>0\) the difference divided by \(x\)
has derivative \((x-1)(1/x+2\mathsf b)\), so its minima on \((0,3]\) are at \(1\) and
\(3\), where it vanishes (\(1<-1/(2\mathsf b)<3\)). By functional calculus and
\(\Tr B=0\),
\[
 \Tr S_0\log S_0\le(1+\mathsf b)\Tr B^2+\mathsf b\Tr B^3\le
 (2\log3-2)\mathsf P-12\mathsf b=3\log3-(2\log3-2)(3-\mathsf P),
\]
using \(z\ge\mathsf P-2\) and \(\mathsf b<0\). Since
\(S(\Omega)=\log D-\frac1D\Tr S_0\log S_0\), the bound follows.

\emph{Mixed states.} Refine each pair state into a pure ensemble, independently.
\(\Omega\) is the corresponding average of pure-case operators, and each \(p_X\) is
affine in each of its two refinements, so the average of \(\mathsf P\) equals the
mixed \(\mathsf P\). Concavity of entropy gives the bound.

\emph{Equality.} The aligned choice gives eigenvalue \(3\) on the common product
line, \(1\) with multiplicity \(d_A+d_B+d_C-3\), and \(0\) elsewhere, so
\(\Tr S_0\log S_0=3\log3\). Conversely, equality forces \(\mathsf P=3\), so each
pair of marginals has overlap one, hence both are the same pure state (by
Cauchy--Schwarz and \(\Tr\rho^2\le1\)). A bipartite state with pure marginals is
their product.
\end{proof}

Since the receiver entropy is fixed by the masses and the resets, at these fixed
masses the coherent-information optimum of the corresponding three-site sector
mixture is attained by aligned product inputs. The theorem says nothing about
other masses or additional sectors. The strong-majorization counterexample of
Song and Chen~\cite{SongChen26} concerns a Ky Fan partial-sum comparison, not the
von Neumann entropy, and does not contradict Theorem~\ref{thm:triangle}.

\section{What fails}\label{sec:fails}

\noindent\textbf{Status.} Written proofs with exact rational fixtures; not
Lean-verified; novelty unverified. These are obstructions to specific proof
mechanisms. None is a counterexample to additivity.

\begin{lemma}\label{lem:f3concave}
\(f_3\) is strictly concave on \((54^{-1/3},1/3)\), and \(b_3(x_0)\) lies in this
interval.
\end{lemma}

\begin{proof}
With \(\mathsf L(x)=\log\frac{2x}{1-x}\), differentiation of~\eqref{eq:f3prime}
gives \(x(1-x)\frac{d}{dx}\log f_3'(b_3(x))=1/\mathsf L(x)-\frac{2/9}{x-1/3}\). Both
\(\mathsf L\) and \(\frac92(x-\frac13)\) vanish at \(1/3\), and
\(\mathsf L'=1/(x(1-x))<9/2\) on \((1/3,2/3)\), so the expression is positive
there. Since \(b_3\) decreases, \(f_3'\) decreases in \(g\) on
\((b_3(2/3),1/3)=(54^{-1/3},1/3)\). Finally \(x_0\approx0.611\in(1/3,2/3)\).
\end{proof}

\begin{proposition}[No sharp one-site scalar flow]\label{prop:onesite}
There are no right-differentiable \(w,\Phi\) with \(w(0)=0\), \(\Phi(0)>0\) such that
\[
 t\mapsto\bigl[(\Tr e^{H/(1-t)})^{1-t}+w(t)e^{\Tr(H)/3}\bigr]/\Phi(t)
\]
is nonincreasing for every Hermitian \(H\) on \(\C^3\) and has equal values at
\(t=0\) and \(t\uparrow1\) for the aligned optimizer \(H_0\) of spectrum
\((x_0,\frac{1-x_0}2,\frac{1-x_0}2)\).
\end{proposition}

\begin{proof}
Universal monotonicity and equal endpoint values force the normalized flow at
\(H_0\) to be constant, so its right derivative vanishes at \(0\). For an aligned
thermal \(H\) with spectrum \((x,\frac{1-x}2,\frac{1-x}2)\), dividing the initial
derivative by \(\Tr e^H\) gives \(-f_3(b_3(x))+w'(0)b_3(x)-(\log\Phi)'(0)\le0\),
with equality at \(x_0\); here \(e^{\Tr(H)/3}/\Tr e^H=b_3(x)\). So the affine
function \(g\mapsto w'(0)g-(\log\Phi)'(0)\) would lie below \(f_3\) near
\(b_3(x_0)\) and touch it there, which is impossible at an interior point of strict
concavity (Lemma~\ref{lem:f3concave}).
\end{proof}

\begin{proposition}[Uniform scalar-schedule no-go]\label{prop:scalarnogo}
Consider any absolutely continuous \(w\ge0\) with \(w(0)=0\), \(w(1)=3\), and any
integrable \(c\) such that for almost every \(t\)
\[
 c\ge\sup_{0\le u\le1/3}\bigl[(w'-cw)u^{1-t}-f_3(u)\bigr].
\]
Then \(\int_0^1c\,dt\ge\log C_3+\kappa\) for a constant \(\kappa>0\) independent of
the schedule. In particular no scalar schedule of this kind makes the error term
of Theorem~\ref{thm:nearadd} vanish.
\end{proposition}

\begin{proof}
Use \(L,g\) of Section~\ref{sec:nearadd} and put \(K=w'-cw\),
\(\delta=c-(\log(L+w))'\). From \(L'=-f_3(g)L\) and \(g^r=1/L\),
\((1+w/L)\delta=c-Kg^r+f_3(g)\ge0\). Choose \(u_1<g(0)<u_2\) in the strict
concavity region. For small \(t\) pick \(\theta\in(0,1)\) with
\(\theta u_1^r+(1-\theta)u_2^r=g^r\). Averaging the support inequality at
\(u_1,u_2\) cancels \(K\): \(c-Kg^r+f_3(g)\ge
f_3(g)-\theta f_3(u_1)-(1-\theta)f_3(u_2)=:\kappa_0(t)\), which is independent of the
schedule, positive at \(t=0\) by strict concavity, and so at least some \(\kappa_1>0\)
on an initial interval \([0,t_1]\). At \(u=0\), \(c\ge0\); at \(u=1/3\),
\(K\le3^r(c+\log3)\), so \(w'\le c(w+3)+3\log3\). If \(\int c\ge\log C_3+1\) there
is nothing to prove; otherwise Gr\"onwall bounds \(w\) by a universal constant
\(W\), and \(L\ge e^a\). Hence \(\delta\ge\kappa_1/(1+W e^{-a})\) on \([0,t_1]\) and
\(\delta\ge0\) elsewhere. Since \(\int_0^1(\log(L+w))'=\log((e^a+3)/Z(0))=\log C_3\),
integration gives the claim.
\end{proof}

For the local steps, fix a qubit \(i\) with unbiased reset (\(p_i=1/2\)) removed by an
unbiased measurement with conditionals \(\sigma_\pm\), and put
\(\Delta=S(\rho)-\frac12\sum_\pm S(\sigma_\pm)\) and \(G_{i,0}\) as in the proof of
Theorem~\ref{thm:entropy}. A fixed-axis induction for Theorem~\ref{thm:qutrit}
would follow from either
\begin{align}
 \Delta-f(G_{i,0}(\rho))&\ge f_3\bigl(\tfrac12\textstyle\sum_\pm G_Q(\sigma_\pm)\bigr)
 -\tfrac12\textstyle\sum_\pm f_3(G_Q(\sigma_\pm)),\tag{LD\(_{\mathrm{avg}}\)}\label{eq:ldavg}\\
 \Delta-f(G_{i,0}(\rho))&\ge f_3\bigl(G_Q(\rho)\bigr)-\tfrac12\textstyle\sum_\pm f_3(G_Q(\sigma_\pm)).\tag{LD\(_{\mathrm{true}}\)}\label{eq:ldtrue}
\end{align}

\begin{proposition}[Averaged-Gibbs counterexample]\label{prop:avgce}
\eqref{eq:ldavg} fails for a state of a qubit, a qutrit \(Q\) and a reference \(R\)
of dimension \(5\), and for full-rank perturbations of it.
\end{proposition}

\begin{proof}
Let \(R\) have orthonormal labels \(r_0,\dots,r_4\) and let the code space be two
orthogonal qutrit blocks indexed by \(j\in\{0,1,2\}\). On block 1 both
isometries \(V_\pm\) send \(j\mapsto\ket{j_Q,r_0}\). On block 2, \(V_+\) sends
\(j\mapsto\ket{j_Q,r_1}\) and \(V_-\) sends \(j\mapsto\ket{0_Q,r_{j+2}}\). Let
\(\varsigma=p\,\one_3/3\oplus(1-p)\one_3/3\) with \(p=999/1000\), let
\(T=(\ket+V_++\ket-V_-)/\sqrt2\) (an isometry) and \(\rho=T\varsigma T^*\). The
outcomes \(\pm\) have probability \(1/2\), and \(\rho\), \(\sigma_\pm=V_\pm\varsigma
V_\pm^*\) all have the spectrum of \(\varsigma\), so \(\Delta=0\) and hence
\(f(G_{i,0})=0\). Directly, \(G_Q(\sigma_+)=p/3+(1-p)/3=1/3\), while
\(G_Q(\sigma_-)=p/3\), since on block 2 the \(R\)-labels carry only \(Q=0\) (with the
isotropic-regularization convention for the boundary). Both values lie in the
closure of the strict concavity interval, \(p/3\) in its interior, so the right side
of~\eqref{eq:ldavg} is strictly positive while the left side is \(0\). Mixing in
\(\epsilon\one/\dim\) keeps the measurement unbiased; entropies and the
classical-block geometric means are continuous here, so the strict violation
persists for small \(\epsilon>0\).
\end{proof}

In this example \eqref{eq:ldtrue} holds: only the line through \(r_0\) supports a
full \(Q\)-cylinder, so \(G_Q(\rho)=p/3\) and the right side of~\eqref{eq:ldtrue} is
negative. Averaging \(G_Q\) over outcomes therefore discards essential information.
The next fixture shows that keeping \(G_Q(\rho)\) is still not enough at a fixed axis.

\begin{proposition}[Fixed-axis counterexample]\label{prop:fixedce}
\eqref{eq:ldtrue} fails for an explicit full-rank rational state on
\(\C^2\otimes Q\otimes\C^3\).
\end{proposition}

\begin{proof}
Let \(\rho=\frac12(\proj+\otimes\sigma_++\proj-\otimes\sigma_-)\), with \(\sigma_\pm\)
diagonal on \(Q\otimes R\), \(R=\C^3\). Put \(w=9/10\) and \(\epsilon=10^{-18}\). For
\(R=0\) and \(R=2\) both \(\sigma_\pm\) have mass \(w/2\) and uniform \(Q\)-law. For
\(R=1\) both have mass \(1-w\), with \(Q\)-law
\(((1-\epsilon)/2,(1-\epsilon)/2,\epsilon)\) in \(\sigma_+\) and
\(((1-\epsilon^3)/2,(1-\epsilon^3)/2,\epsilon^3)\) in \(\sigma_-\). All 18 diagonal
entries are positive and the readout is unbiased.

Since \(\rho\) is classical in the measured basis, \(\Delta=\log2\) and
\(G_{i,0}(\rho)=\mathrm{BC}/2\), with Bhattacharyya coefficient
\(\mathrm{BC}=w+(1-w)\bigl[\sqrt{(1-\epsilon)(1-\epsilon^3)}+\epsilon^2\bigr]\ge
1-(1-w)(\epsilon+\epsilon^3)\). With \(s=\sqrt{1-\mathrm{BC}^2}\), the left side
of~\eqref{eq:ldtrue} is \(\log2-h(\frac{1+s}2)\le s^2\le4(1-w)\epsilon\). On the
other side, \(G_Q(\sigma)=\sum_R(\prod_q\sigma(q,R))^{1/3}\) for diagonal \(\sigma\),
so
\[
 g_\pm:=G_Q(\sigma_\pm),\qquad
 g_+-g_-=(1-w)4^{-1/3}\bigl[\epsilon^{1/3}(1-\epsilon)^{2/3}-\epsilon(1-\epsilon^3)^{2/3}\bigr]
 \ge\tfrac14(1-w)4^{-1/3}\epsilon^{1/3},
\]
and \(G_Q(\rho)=\frac12(g_++g_-)\) exactly, because \(\log\rho\) is block diagonal
in the measured basis. Both \(g_\pm\in[0.30,0.31]\), whose preimages under \(b_3\)
lie in \([1/2,3/5]\). There \(-f_3''\ge1/20\): differentiating~\eqref{eq:f3prime},
\(-f_3''(g)=f_3'(g)\,\frac{3}{g(3x-1)}\bigl[\frac1{\mathsf L}-\frac{2/9}{x-1/3}\bigr]\)
with \(f_3'(g)\ge9/10\), \(3/(g(3x-1))\ge9\) and
\(\frac1{\mathsf L}-\frac{2/9}{x-1/3}\ge\frac1{120}\) on \([1/2,3/5]\) (as
\(\frac92(x-\frac13)-\mathsf L\ge\frac1{30}\) and both are below \(2\)). Strong
concavity then gives a right side of~\eqref{eq:ldtrue} of at least
\(\frac1{160}(g_+-g_-)^2\ge(1-w)^2\epsilon^{2/3}/(2560\cdot4^{2/3})\), which exceeds
\(4(1-w)\epsilon\) because \(\epsilon^{1/3}=10^{-6}<(1-w)/(10240\cdot4^{2/3})\).
\end{proof}

The mechanism is that the geometric mean picks up an \(\epsilon^{1/3}\) increment from
a previously dark qutrit coordinate, giving a Jensen gap of order
\(\epsilon^{2/3}\) against a qubit slack of order \(\epsilon\). Adaptive
equalization (Theorem~\ref{thm:qutrit}) still succeeds on this state: an unbiased
axis complementary to the displayed one gives identical conditionals.

\begin{proposition}[No unbiased qutrit removal]\label{prop:noqutrit}
Let \(\sigma_z=\mathrm{diag}(z,\frac{1-z}2,\frac{1-z}2)\) and
\(\rho=\frac12(\sigma_x\otimes\proj0_R+\sigma_y\otimes\proj1_R)\) with distinct
\(x,y\in(1/3,2/3)\). For every projective qutrit basis unbiased for \(\rho_Q\), the
entropy decrement \(\Delta_Q\) of measuring \(Q\) satisfies
\(\Delta_Q=\frac12[f_3(b_3(x))+f_3(b_3(y))]<f_3(G_Q(\rho))\).
\end{proposition}

\begin{proof}
\(\rho_Q=\sigma_{(x+y)/2}\) has a nondegenerate top eigenvector \(\ket0\) and
degenerate remaining levels, so unbiasedness forces
\(|\langle u_b|0\rangle|^2=1/3\) for each basis vector, and then each \(\sigma_x\),
\(\sigma_y\) gives every outcome probability \(1/3\). So \(R\) stays uniform given
each outcome, \(\Delta_Q=\frac12[S(\sigma_x)+S(\sigma_y)]\), while
\(G_Q(\rho)=\frac12[b_3(x)+b_3(y)]\). Strict concavity
(Lemma~\ref{lem:f3concave}) gives the inequality.
\end{proof}

This does not contradict Proposition~\ref{prop:qutritref}, which may use \(H(R)\);
recursive removal of a qutrit subtracts exactly that entropy. A proof for two or
more unrestricted \(M_4\) factors needs a different mechanism.

\subsection*{The complex phase obstruction at three uses}

The next two results show that the reality hypothesis in
Theorem~\ref{thm:threeuse}(i) is not an artifact of the bookkeeping. They are
obstructions to proof mechanisms; neither is a coherent-information violation.

\begin{proposition}[An independent ninth constraint]\label{prop:ninth}
Take \(M_4\otimes\cN_1\otimes\cN_1\) (pure qubit resets \(\ket0\)), \(0<\mu<1/6\),
masses \(\mu\) on the sectors \(Q,QA,QB\), \(3\mu\) on \(AB\) and \(1-6\mu\) on the
fully active sector, and active states
\(Q:(e_1+e_2)/\sqrt2\), \(QA:(e_1\ket0+e_0\ket1)/\sqrt2\),
\(QB:(ie_2\ket0+e_0\ket1)/\sqrt2\), \(AB:(\ket{01}+\ket{10})/\sqrt2\). Let \(\varphi\)
be the top eigenvector of the environment state \(X_0\) of the proper sectors. Then the only
Hermitian \(H\) on \(E_Q\) satisfying the three proper conditions
in~\eqref{eq:gramconstraints} is a multiple of
\(H_\star=i(\ket{e_1}\bra{e_2}-\ket{e_2}\bra{e_1})\), and
\(\langle\varphi|H_\star\otimes\one|\varphi\rangle\ne0\). The same holds for all
full-rank qubit resets close enough to \(\ket0\).
\end{proposition}

\begin{proof}
On the span of \(a=e_1\ket{00}\), \(b=e_2\ket{00}\), \(d=e_0\ket{01}\),
\(c=e_0\ket{10}\), \(X_0\) has diagonal \(\mu\) and off-diagonal entries of modulus
\(\mu/2\) around the oriented cycle \(a,b,d,c\), with phases \((1,i,1,1)\). The other
nonzero blocks are two rank-one copies of the Bell state from \(AB\), with eigenvalue
\(\mu\). A diagonal gauge makes all four edge phases \(\pi/8\), and the Fourier modes
give eigenvalues \(\mu[1+\cos(\pi/8+\pi k/2)]\). So the top eigenvalue
\(\mu(1+\cos(\pi/8))\) is simple, and its eigenvector has equal moduli with a
nonreal relative phase on the edge \(a,b\). The two pair conditions force \(H\) to be
supported on the entries \((1,2),(2,1)\), and the singleton condition forces the
real part there to vanish, leaving \(H_\star\). Only \(a,b\) contribute to
\(\langle\varphi|H_\star\otimes\one|\varphi\rangle\), and their relative phase is
nonreal, so the value is nonzero. Strict statements persist under small
perturbations of the resets by continuity and the simple spectral gap.
\end{proof}

Preserving the top eigenvalue to first order is likewise an independent ninth
condition here, since \(\lambda_{\max}'(0)=\lambda_{\max}(X_0)\langle\varphi|H_\star\otimes\one|\varphi\rangle\ne0\).
The example does not say that the configuration beats the product.

\begin{proposition}[A triangle prefers a complex phase]\label{prop:triangle-phase}
Let \(X_x\) be the \(3\times3\) Hermitian matrix with diagonal \(3\), off-diagonal
moduli \(1\), and cycle holonomy \(\theta\in[0,\pi]\), so that
\(\lambda_{\max}(X_x)=3+x\) with \(x=2\cos(\theta/3)\in[1,2]\). For \(m\ge0\) let
\(F_m(x)=-\Tr X_x\log X_x+(3+x)\log(3+x)-(3+x+m)\log(3+x+m)\), the entropy after
adding mass \(m\) along a top eigenvector. Then \(F_m\) is strictly convex on
\([1,2]\) and its unique minimizer is \(x=1\) (holonomy \(\pi\)) for \(m=0\), the
solution in \((1,2)\) of
\(3(x^2-1)\int_0^\infty\det(t+X_x)^{-1}dt=\log(1+m/(3+x))\) for \(0<m<m_c\), and
\(x=2\) (holonomy \(0\)) for \(m\ge m_c=2e^{3/2}-5\approx3.963\).
\end{proposition}

\begin{proof}
\(p_x(t)=\det(t+X_x)=(t+3)^3-3(t+3)+x^3-3x\). Differentiating the trace-log integral
representation twice gives \(S_0'(x)=3(x^2-1)I_x\) and
\(S_0''(x)=6xI_x-9(x^2-1)^2J_x\), where \(S_0=-\Tr X_x\log X_x\),
\(I_x=\int_0^\infty p_x^{-1}\) and \(J_x=\int_0^\infty p_x^{-2}\). Since
\(p_x(0)\ge16\) and \(p_x\) increases in \(t\), \(J_x\le I_x/16\), and
\(96>81\ge9(x^2-1)^2\), so \(S_0''>0\). Also
\(F_m'(x)=S_0'(x)-\log(1+m/(3+x))\) is increasing, \(F_m'(1)=-\log(1+m/4)\), and the
left derivative at \(2\), computed from the spectrum
\(5,\,2+r/2\pm\sqrt{3r-3r^2/4}\) at \(x=2-r\), is \(F_m'(2)=\frac32-\log\frac{5+m}2\),
which changes sign at \(m_c\).
\end{proof}

This triangle occurs inside a restricted sector family of
\(M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\): with pure qubit resets \(\ket0\) and active
qubits \(\ket0\), let \(Q\) be active in \(Q,QA,QB\) with mass \(2/10\) each and with
the three normalized edge vectors (one freely phased) as \(Q\)-states, put mass
\(3/10\) on \(AB\) and route the fully active mass \(1/10\) to a top eigenvector.
The environment on \(Q\) is then \(X_x/10\) plus the routed term, and
Proposition~\ref{prop:triangle-phase} with \(m=1\) gives a strictly complex optimal
holonomy within the family. This persists for nearby full-rank qubit resets. The
family fixes the magnitudes and supports, so it is not a coherent-information
violation; other configurations, including the product, may do better.

\paragraph{Numerical evidence (not proof).} Independent local searches on the
unrestricted complex problem found no credible excess over the product value:
352 coherent-information multistarts over 11 configurations, including
\(M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\) for three bias pairs and \(M_4^{\otimes3}\),
and 336 fixed-law entropy attacks on \(M_4^{\otimes3}\), 688 optimizations in all.
The largest observed excess was at the level of floating-point error. These are
local optimizations, not certificates.

\section{Open problems and verification of Part~II}\label{sec:part2status}

\paragraph{Open.} Exact additivity for one \(M_4\) with two qubit platypus
factors over complex inputs (the rank-three phase case of
Section~\ref{sec:fails}), and with three or more qubit factors (whether
\(\mathsf E\) can be replaced by \(0\)); any statement for
two or more unrestricted \(M_4\) factors, in particular weak additivity and the
quantum capacity of \(M_4\); positive-order R\'enyi and von Neumann alignment for
general masses, resets and dimensions beyond Theorems~\ref{thm:rank}
and~\ref{thm:triangle}.

\paragraph{Verification and disclosure for Part~II.}
The written mixed proof uses Proposition~\ref{prop:Ecert}; the
directed-interval certificate is described in Appendix~\ref{app:checks}.
A clean-checkout build of the public top-level Lean~4.36 target
\texttt{PlatypusV2.M4MixedRelease} checks the literal printed integral,
the mixed upper bound and the attaining product input, including the
closed bias range and the empty qubit family. It also checks the
stronger strict bound of \(0.002\) bits. The 328 project modules built
without warnings, and the headline has no unproved mathematical
premises. The four closing declarations use only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. This is kernel verification of the stated mixed theorem, not independent
human refereeing.

\paragraph{Code availability.}
The dependency-closed Lean~4.36.0 package, including the three
headline Challenge/Solution statements, is available at the
\href{https://github.com/jjtripodo-lgtm/platypus-v2-lean/tree/d716bc322f13692eae909015a5554a0f29411b0a}{immutable public commit
\texttt{d716bc322f13}} (full SHA in the link). Its README documents
the exact statement scope, paper-to-Lean definition crosswalk, build
instructions and axiom audit. The package includes the Part~I
heterogeneous maximum as well as the two mixed headline declarations.

Earlier private Lean~4.35 replays covered the one-use \(M_4\) maximum,
the minimum-rank law, the balanced-triangle inequality and its equality
case, and attainment of the restricted physical maximum for fixed
planes. The general comparison between restricted and unrestricted
singletons for nonflat resets, and the restricted three-use theorem,
remain written results here. The retained-qutrit estimate has a scoped
positive-definite replay; no separate full-scope formalization of the
standalone statement is claimed here. Floating-point searches are
falsification tests, not proof or priority evidence. AI systems
contributed substantially to the work; no human proof verification is
claimed.

\appendix
\section{Numerical controls for Part~I}
The script \texttt{verify.py} (in the v1 directory) (NumPy and SciPy) checks, with fixed seeds:
\begin{enumerate}[label=(\arabic*)]
\item \(C(1/2)=\frac{1+\sqrt5}2\) and a near-endpoint check
\(\lvert C(1-10^{-9})-2\rvert<10^{-6}\);
\item Lemma~\ref{lem:integral} for unnormalized positive definite inputs by
quadrature (maximum error \(2\cdot10^{-14}\));
\item Lemma~\ref{lem:triangle} on 6{,}000 instances;
\item Proposition~\ref{prop:js} on 2{,}000 pairs of states up to dimension 4;
\item convexity of \(f_p\) on a grid of 25 parameters;
\item Theorem~\ref{thm:entropy} on 2{,}000 random states of up to three qubits;
\item Theorem~\ref{thm:tensor} on 2{,}000 Hermitian operators on up to three
qubits, with both \(d_i=e^{h(p_i)}\) and random \(d_i\);
\item Corollary~\ref{cor:product} on 2{,}000 instances with random entangled
sector states;
\item Proposition~\ref{prop:attain} for 12 values of \(p\) (maximum observed error below
\(2\cdot10^{-13}\));
\item direct maximization of two-use coherent information for the parameter
pairs \((\frac12,\frac12)\), \((0.7,0.55)\) and \((0.9,0.6)\), with 20 random starts each.
The best values approach the bound from below, to within \(10^{-8}\).
\end{enumerate}
An independent script, \texttt{heterogeneous.py}, evaluates three-use
coherent information directly from the isometries. For each of
\((0.5,0.7,0.9)\), \((0.5,0.95,1)\), \((0.5,1-10^{-9},1)\) and \((1,1,1)\),
the product construction agrees with the formula within \(10^{-11}\) nats.
None of 72 random joint inputs per triple exceeded the bound within that
tolerance.

Separate adversarial searches (60 Nelder--Mead runs each, on two and three
qubits) minimized the slack in Theorems~\ref{thm:entropy} and~\ref{thm:tensor}.
They found minima \(7\cdot10^{-8}\) and a ratio of \(1.00002\), consistent with
sharp inequalities. A three-use search at \(p=1/2\) over \(27\times27\) inputs
found no value above \(3\log\varphi\).

\section{Checks for Part~II}\label{app:checks}
The following were run for this version; outputs are recorded in
\texttt{CHECKS.txt}.
\begin{enumerate}[label=(\arabic*)]
\item The script \texttt{check\_m4\_mixed\_capacity\_defect.py}, run with arguments
\texttt{256 9} (Python, \texttt{mpmath.iv}, 30 digits), is the directed-interval certificate of
Proposition~\ref{prop:Ecert}. It reproduced the enclosure stated there and passed
its assertions \(\mathsf E<0.001561\) nats and \(\mathsf E/\log2<0.00226\) bits.
The separate exact Lean certificate uses a rational step majorant and a
zero terminal remainder to give the stronger bound on the same integral.
\item \texttt{check\_universal\_rank\_small.js} (Node.js, exact arithmetic over
\(\mathbb F_{101}\), whose rank is a lower bound for the rational rank): for three
ternary sites, all \(27\) rank triples in \(\{1,2,3\}^3\), all nonempty occupied
mask families and four deterministic state families, \(27{,}540\) cases. No case
fell below \(R_*\), and the aligned family attained \(R_*\) in all \(6{,}885\) of
its cases. This tests Theorem~\ref{thm:rank}; it does not prove it.
\item \texttt{check\_part2\_numeric.py} (NumPy, SciPy, mpmath), falsification
controls only: \(C_3=R_0\) and \(Q^{(1)}(M_4)=\log R_0\) (grid);
quadrature \(\mathsf E\approx0.001343\) nats; Theorem~\ref{thm:qutrit} on 600
random states of a qutrit and one or two biased qubits;
Proposition~\ref{prop:qutritref} on 600 states with references of dimension
\(1\)--\(3\); inequality~\eqref{eq:relaxed} on 400 random Hermitian operators;
high-precision evaluation of the fixtures of Propositions~\ref{prop:avgce}
and~\ref{prop:fixedce}; Theorem~\ref{thm:triangle} on 300 random triangles in
dimensions up to \((2,3,4)\); the plane-restricted single-site value for
\(M_4|_P\); the concavity derivative formula of Lemma~\ref{lem:f3concave};
real-input three-use coherent information for \(M_4\otimes\cN_{p_A}\otimes\cN_{p_B}\)
at three bias pairs (12 local searches and 300 random configurations, best value
within \(2\cdot10^{-9}\) nats below the product bound); and the minimizers in
Proposition~\ref{prop:triangle-phase}. No violation was found.
\end{enumerate}

\end{document}